\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=72bp,vmargin=72bp]{geometry}
\usepackage{amsmath,amsthm}
\makeatletter
\providecommand{\IfClassLoadedTF}{\@ifclassloaded}
\makeatother
\IfFileExists{latexml.sty}{\usepackage{latexml}}{\newif\iflatexml}
\iflatexml\else%

\newtheoremstyle{statementstyle}{0pt}{0pt}{\normalfont}{}{}{}{\newline}{%
\Heading{\thmname{#1}\thmnumber{~#2}}{\thmnote{#3}}}
\NewCommandCopy{\Declare}{\newtheorem}
\RenewDocumentCommand{\newtheorem}{s m}{%
  \theoremstyle{statementstyle}
  \AddToHook{env/#2/before}{
  \begin{statementframe}}
    \AddToHook{env/#2/after}{
  \end{statementframe}}
  \IfBooleanTF{#1}{\Declare*{#2}}{\Declare{#2}}%
}
\fi
\newcommand{\PaperTitle}{Prescribing resolution time one variable at a time}
\newcommand{\PaperAuthor}{Karan Tandon}
\newcommand{\PaperDepartment}{Department of Computer Science}
\newcommand{\PaperUniversity}{Princeton University}
\newcommand{\PaperEmail}{kt4454@cs.princeton.edu}
\newcommand{\PaperDate}{1 January 2027}

\usepackage{amsmath,amssymb}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\newcommand{\CorrespondingAuthor}{\href{mailto:\PaperEmail}{\PaperAuthor}}
\iflatexml\else%
\usepackage{fix-cm}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}
\usepackage[scale=0.94]{FiraSans}
\usepackage[scale=0.94]{FiraMono}
\usepackage{libertinust1math}
\usepackage[stretch=35]{microtype}
\usepackage{ragged2e}
\newcommand{\HeadingEmphasis}{\sffamily\bfseries}
\AddToHook{begindocument/end}{%
  \fontdimen3\font=1.5\fontdimen3
  \fontdimen4\font=1.5\fontdimen4
}
\AtBeginDocument{%
  \let\Normal\normalsize
  \renewcommand{\normalsize}{\Normal\fontsize{12bp}{16bp}\selectfont}
  \normalsize
  \justifying{}
  \setlength{\emergencystretch}{2em}
  \setlength{\parindent}{15bp}
}

\usepackage{mdframed}
\newlength{\RuleWidth}
\newlength{\StatementInset}
\newcounter{statementnumber}[section]
\renewcommand{\thestatementnumber}{\thesection.\arabic{statementnumber}}
\makeatletter
\newcommand{\AfterHeading}{\@afterindentfalse\@afterheading}
\makeatother
\newmdenv[
  leftline=true,rightline=false,topline=false,bottomline=false,
  linecolor=accent,linewidth=\RuleWidth,
  innerleftmargin=\dimexpr\StatementInset-\RuleWidth\relax,
  innerrightmargin=0pt,innertopmargin=0pt,innerbottommargin=0pt,
  skipabove=12bp,skipbelow=12bp
]{statementframe}
\newcommand{\Heading}[2]{%
  {\sffamily\fontsize{14bp}{20bp}\selectfont
    {\bfseries\color{accent}#1}\hspace{9.1bp}%
  \HeadingEmphasis{}#2}%
}

\renewenvironment{proof}[1][\proofname]{%
  \par\addvspace{12bp}
  \pushQED{\qed}%
  \noindent{\sffamily\bfseries\color{accent}#1.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}
\newenvironment{statementblock}[3]{%
  \begin{statementframe}
    \refstepcounter{statementnumber}\label{thm:#2}
    \noindent\hypertarget{result:#2}{}%
    \bookmark[rellevel=1,keeplevel,dest=result:#2]
    {#1 \thestatementnumber\space #3}%
    \Heading{#1~\thestatementnumber}{#3}\par
    \nobreak\vspace{4bp}%
    \AfterHeading%
  }{%
  \end{statementframe}%
}

\newenvironment{namedproof}[3]{%
  \par\addvspace{12bp}
  \pushQED{\qed}
  \noindent\hypertarget{proof:#2}{}\label{proof:#2}%
  {\sffamily\bfseries\hyperlink{result:#2}{#3 of
  #1~\ref*{thm:#2}}.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}

\usepackage{xcolor,titlesec,fancyhdr}
\usepackage{tikz}
\usepackage[labelfont=bf]{caption}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{accent}{HTML}{00605A}
\definecolor{secondaryink}{HTML}{525252}
\definecolor{ink}{HTML}{171717}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfdisplaydoctitle=true,pdflang=en-US,colorlinks,allcolors=accent,
bookmarksnumbered=true}
\newcommand{\Running}{%
  \ifnum\PreviousTotalPages<8\relax\else
  \ifnum\value{page}>1\relax
  {\sffamily\fontsize{10bp}{14bp}\selectfont\color{secondaryink}%
    \sbox{0}{\FirstMark{2e-left}}%
  \ifdim\wd0>\linewidth\relax Section~\thesection\else\usebox{0}\fi}%
  \fi
  \fi
}
\let\FootnoteSize\footnotesize
\renewcommand{\footnotesize}{\FootnoteSize\fontsize{10bp}{14bp}\selectfont}
\renewcommand{\footnoterule}{%
  \kern-8bp
  {\color{secondaryink}\hrule width 72bp height 0.5bp}%
  \kern\dimexpr8bp-0.5bp\relax
}
\titlespacing*{\section}{0pt}{20bp}{8bp}
\titlespacing*{\subsection}{0pt}{20bp}{8bp}
\titlespacing*{\subsubsection}{0pt}{20bp}{8bp}

\titleformat{\section}
{\sffamily\fontsize{16bp}{20bp}\selectfont\bfseries\raggedright}
{\color{accent}\thesection}{10.4bp}{}
\titleformat{\subsection}
{\sffamily\fontsize{14bp}{20bp}\selectfont\bfseries\raggedright}
{\thesubsection}{9.1bp}{}
\titleformat{\subsubsection}
{\sffamily\fontsize{12bp}{16bp}\selectfont\bfseries\raggedright}
{\thesubsubsection}{7.8bp}{}
\newcommand{\Leaf}{%
  \pgfpathmoveto{\pgfpointxy{0.02}{0.02}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.98}{0.02}}{\pgfpointxy{0.98}{0.98}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.02}{0.98}}{\pgfpointxy{0.02}{0.02}}
  \pgfusepath{fill}
}
\newcommand{\Corner}{%
  \begin{tikzpicture}[x=0.2\Side,y=-0.2\Side]
    \foreach \i in {0,...,4}{
      \foreach \j in {0,...,4}{
        \ifnum\numexpr\i+\j\relax<5
        \pgfmathtruncatemacro{\tone}{100-13*(\i+\j)}
        \begin{scope}[shift={(-1-\i,\j)},
          rotate around={90*(\i+\j):(0.5,0.5)},color=accent!\tone]
          \Leaf
        \end{scope}
        \fi
      }
    }
  \end{tikzpicture}%
}
\newlength{\Side}
\newlength{\Bloom}
\newcommand{\Divider}{%
  \noindent\makebox[\linewidth][s]{%
    \color{accent}\leaders\hrule height 0.75bp\hfill
    \kern8bp
    \raisebox{\dimexpr(0.75bp-\height)/2\relax}[0pt][0pt]{%
      \begin{tikzpicture}[x=0.35355\Bloom,y=0.35355\Bloom]
        \foreach \angle in {45,135,225,315}{
          \begin{scope}[rotate=\angle]
            \Leaf
          \end{scope}
        }
      \end{tikzpicture}%
    }%
    \kern8bp
    \leaders\hrule height 0.75bp\hfill
  }\par
}
\newcommand{\Byline}[2]{%
  \par\addvspace{20bp}
  {\fontsize{13bp}{20bp}\selectfont
  {\color{accent}\bfseries#1}, #2\par}
}
\renewcommand{\maketitle}{%
  \begingroup
  \sffamily\raggedright{}
  {\fontsize{12bp}{16bp}\selectfont\color{secondaryink}\PaperDate%
    \ifdim\Side>0pt\relax
    \hfill
    \raisebox{\dimexpr\fontcharht\font`0-\height\relax}[0pt][0pt]{%
    \Corner}%
    \fi
  \par}
  \addvspace{8bp}
  {\fontsize{22bp}{28bp}\selectfont\bfseries
    \ifdim\Side>0pt\relax
    \addtolength{\linewidth}{-\dimexpr\Side+8bp\relax}
    \setlength{\hsize}{\linewidth}
    \fi
    \setlength{\rightskip}{0pt plus \linewidth}
    \setlength{\parfillskip}{0pt}
  \PaperTitle\par}
  \Byline{\CorrespondingAuthor}
  {\PaperDepartment, \PaperUniversity}
  \endgroup
}
\renewenvironment{abstract}{%
  \par\addvspace{20bp}
  \pdfbookmark[1]{\abstractname}{abstract}
  \noindent{\sffamily
    \fontsize{16bp}{20bp}\selectfont\bfseries
  \color{accent}\abstractname\par}
  \nobreak\vspace{4bp}
  \setlength{\parindent}{0pt}
  \setlength{\parskip}{8bp}
  \ignorespaces%
}{%
  \par\nobreak\vspace{12bp}
  \setlength{\parskip}{0pt}
  \nointerlineskip\Divider%
}
\fi
\iflatexml%
\usepackage{amssymb}
\usepackage{xcolor}
\definecolor{accent}{HTML}{00605A}
\usepackage{hyperref}
\title{\PaperTitle}
\author{\CorrespondingAuthor\\\PaperDepartment, \PaperUniversity}
\date{\PaperDate}

\theoremstyle{definition}

\newenvironment{statementblock}[3]{%
  \begin{#1}[#3]\label{thm:#2}%
    \def\End{
  \end{#1}}%
}{\End}

\fi
\begin{document}
\iflatexml\else%
\raggedbottom{}
\color{ink}
\fi

\maketitle
\begin{abstract}
  How much time can a resolution proof save with each extra variable
in memory? We prescribe the savings on a single formula. From the
exact minimum \(k\) to \(ck\log_2 k\), choose any nonincreasing
sequence of integer prices between zero and \(2^{ck}\), for a small
absolute \(c>0\). We construct a minimally unsatisfiable formula
with \(M=k^{O(1)}\) clauses, at most three literals per clause and
at most three occurrences per variable. At price \(D\) the logarithm
of the shortest time is \(\Theta(\log M+D)\). A zero price gives
linear time. The proof counts how often a computation must reopen
a record, even if it switches between several ways to finish.

Deciding whether a variable budget suffices is EXPSPACE-complete.
Now suppose we are given the true minimum \(k\) and a linear proof
at \(k+1\). Can a proof at \(k\) meet a given deadline? This promise
problem is NP-complete for unary deadlines, NEXP-complete for binary
deadlines and EXPSPACE-complete for powers of two given by a binary
exponent.

\end{abstract}

\section{Can we choose where the savings occur?}

Let $T_t$ be the shortest resolution refutation when the clauses
held at any one step may mention at most $t$ distinct variables.
Charge one step for downloading a clause, resolving two clauses
or erasing a clause. We ask for many different times on a single
input. Choosing a new formula for each budget would miss the point.

What is the smallest change in memory that can separate three
different time scales?

Start at the minimum feasible budget \(k\) and add one variable at a time. For a sufficiently small constant \(b>0\), the following three rows can all describe the same formula with \(M\) clauses.

\[\begin{array}{c|c|l}
\text{variables }t & \text{price }D_t & \text{shortest time }T_t \\ \hline
k   & 2^{\lfloor bk\rfloor} & \text{doubly exponential in }k\\
k+1 & k & \text{exponential in }k\\
k+2 & 0 & \text{linear in }M
\end{array}\]

A price measures the extra cost on a logarithmic scale. Zero means that reading the input accounts for the time up to a constant factor. Why insist on this floor? If a proof never used a particular clause, deleting it would leave a proof. Our formulas become satisfiable upon any such deletion.

\begin{statementblock}{Theorem}{main}{Prescribed times}

For some absolute \(0<c<1\) and every sufficiently large integer \(k\), choose \(k\le K\le ck\log_2 k\). Give us any nonincreasing list of integers \(0\le D_t\le 2^{ck}\), one for each \(t=k,\ldots,K\). In polynomial time in \(k+K\) we construct a minimally unsatisfiable formula with \(M=k^{O(1)}\) clauses, width and occurrences at most three and minimum budget \(k\). Its shortest times satisfy

\[ \log_2 T_t=\Theta(\log_2 M+D_t),\quad T_{K+1}=\Theta(M).\]

A zero anywhere on the list already gives \(\Theta(M)\) there and afterwards. If every price is at most \(k\), any polynomially bounded \(K\) works. The constants in the logarithm estimate can change the time by a power. We do not prescribe the number of steps exactly.

\end{statementblock}

For the stronger \hyperref[one-fixed-network-for-the-entire-range]{one-network version} it suffices to understand the opening law, the sparse simulation and the controls. Its key change is to join each pair of adjacent blocks in the product by a single test.

\textbf{Why counting steps is difficult.}
The prover is free to keep useful clauses from several computations
at once. We therefore watch the variables it retains between reads.
A record that disappears and later returns must be opened again.
This gives a lower bound that survives switching. For very small
prices the cost of translating the count back to Boolean clauses
would swamp the answer. There we count individual inferences instead.

A single switch can already buy a linear proof when space counts
literal occurrences~\cite[Theorem 7]{nh}. Here we count distinct
variables and specify a whole curve.
Razborov~\cite[Theorem 3.3]{raz} gives a longer hard range relative
to minimum space. We use his product idea to price consecutive
budgets separately. Our other ingredients are the schedule
game~\cite{gtt}, bounded path duality~\cite{dalmau} and explicit
walks~\cite{hlw}.

\textbf{Can we even identify the first feasible budget?}
Hertel~\cite[Corollary 6.3.2]{hertel} places this question between
PSPACE-hardness and EXPSPACE. We obtain EXPSPACE-completeness.
Here is the deduction from the decision construction in Section~\ref{sec:9}.
The minimum is \(k\) on acceptance and \(K+1\) on rejection, with
\(K=\Theta(k\log k)\). Discard the supplied proof and ask whether \(k\)
variables suffice. This preserves the answer and needs only
the sparse, minimally unsatisfiable formula and the integer \(k\).

\textbf{What if we reveal the minimum?}
Now give the prover the true minimum \(k\) and a linear proof
at \(k+1\). A short proof always exists with that extra variable.
The question is whether a proof at \(k\) meets a deadline.
Its complexity depends on the encoding of the deadline. This
differs from unrestricted proof search~\cite{am}. Only a single
computation and an escape at the larger budget are needed here.

The last section asks what we can recover by measuring times
without seeing the formula. It uses the prescribed curves directly.
The list count also occurs in online isotonic regression~\cite{iso}.
Unlike search for a single target~\cite{search}, here several drops
share a budget of errors and a bound on rounds of feedback.

\section{Why can\textquotesingle t a proof mix the bargains?}\label{sec:1}

Start with the tempting construction. Put three contradictions on disjoint variables, the last consisting of \(z\) and \(\neg z\). A resolution step needs a common variable, so the three proofs cannot cooperate. Unfortunately a proof can use the last pair at a budget of one. Deleting a clause also leaves two untouched contradictions.

Give each choice its own threshold instead. A collection of implication chains forces an output. At too small a budget the output can still appear false to the proof. It need only look consistent for as long as the names being checked stay in memory. At the threshold a forward sweep certifies the output. A second set of checks makes every input clause necessary. Now the choices \textbf{do} share variables. Why should the argument for disjoint proofs say anything about this construction?

Consider the middle budget of the example. Fix the entire sequence of sets of names held by a purported fast proof. The third threshold can still evade that sequence. Substitute its evasive answers, and fix the common switches to their active values. Once the extra checks disappear, the first two contradictions are disjoint again. We can keep the one in which the empty clause first appears. This is why a proof cannot buy half a contradiction from each.

There is a possible accounting error here. Suppose two held clauses simplify to the same clause \(C\). Erasing the first one must leave \(C\) available for the second. Keep a single representative until the last use. Equally, a substitution may change a value only \textbf{after} its name has left memory. These two rules let us charge each step of the extracted proof to a different step of the original.

One difficulty remains. The first alternative must still be expensive when the second opens. Merely knowing its cost at \(k\) tells us nothing about its cost at \(k+1\). We first prove the rule for mixing alternatives. We then build alternatives that stay expensive for an entire interval and assemble the curve.

The useful observation is that even an idle record occupies space. Suppose a computation has four slots and must keep two other records alive while it checks a third. The check can use at most two slots. If one of the other records can be released even briefly, the check may fit into three. We will prove that the \textbf{least crowded instant} during each record\textquotesingle s lifetime gives exactly the right price in an auxiliary model. This is what lets us account for the extra memory instead of assuming the first alternative stays expensive.

\textbf{Conventions and inputs.} A proof starts empty. One step downloads an axiom, adds a resolvent of held clauses or erases one clause. The space charge is the union of variable names in the clauses held at that step, including the new clause. Write \(T_t\) for the minimum steps to the empty clause at cap \(t\) and \(V\) for the least feasible cap. A schedule is a sequence of sets of at most \(t\) names. A trace satisfies every axiom supported in each set and agrees across adjacent intersections. If \(s_t\) is the shortest length with no trace, the trace lemma gives \(s_t\le T_t\le 2^{O(t)}s_t\), allowing infinity. For logarithmic times we can sometimes afford this loss. For actual steps we project the individual operations instead. The rest of the proof supplies the necessary constructions.

\href{https://people.cs.uchicago.edu/~razborov/files/space_vs_depth.pdf\#page=27}{Razborov, Theorem 3.3 and Lemma 6.9} already obtains double exponential length even for space \(o(s^2)\) above a feasible budget \(s\le\sqrt n\) on \(n\) variables, including semantic proofs. His lexicographic product is the starting point. We give a cost identity at \textbf{every} capacity for noninteractive schedules, including infinite costs. We need explicit sparse Boolean inputs and a polynomial description relative to the small budget. We do not improve his quadratic range as a function of \(s\). The \href{https://arxiv.org/abs/2411.14267}{size-depth tradeoffs} also concern different resources. Here repeated work counts even when it adds no new clause to a proof graph. Compare \href{https://www.cs.toronto.edu/~ahertel/WebPageFiles/Papers/PhDThesis17.pdf\#page=99}{Hertel, Section 6.3} for the earlier PSPACE lower bound on the decision problem.

\section{A switch with a known cost}\label{sec:2}

Here is the control we need. With \(d\) current values, update one of them using itself and a second value as parents. The new value needs a temporary slot. The order of updates forces even a proof that recomputes old values to pay for that slot somewhere. A final denial gives a contradiction at exactly \(d+1\) names. Removing the denial gives an output we can force at that price. At \(d\) names any proposed schedule admits consistent replies with the output false whenever tested. We use a separate copy for each threshold.

\subsection{How to force the extra place}\label{how-to-force-the-extra-place}

We give an elementary polynomial size control. Start \(d\) tracks with distinct positive units. A round visits every ordered pair \(i,j\) of different tracks, first by increasing nonzero offset modulo \(d\), then by increasing \(i\). Replace the current name \(x\) on \(i\) by a fresh \(z\) using \(x\land y\to z\), where \(y\) is current on \(j\). Stop after \(dR\) rounds, \(R=2d^2+1\), and deny the last head. A forward proof keeps the current units and needs just one spare name. No parent pair recurs. Each name is used only constantly often since each track leads once and serves once per offset.

Suppose a schedule on \(d\) names had no trace. Split each name into its uninterrupted lifetimes. Mark tested units and close under tested rules. Some tested denial is marked, or the marks themselves satisfy all tests. For each marked head choose a witnessing bag with both parent lifetimes marked. Following same-track parents gives a history on that track all the way to its first unit. Consecutive lifetimes intersect, so their union is an interval. The witnesses need not occur in construction order.

Initially follow the denied head. More generally, suppose the history on \(i\) includes at least \((d-c)R\) complete rounds, and \(c\) other tracks are occupied throughout its interval \(I\). For \(c=d-1\) even one update overfills a bag, since two names of \(i\) coexist. In the last \(R\) complete rounds follow each unreserved partner\textquotesingle s history at each visit. A history missing both ends of \(I\) lies inside it. It covers at least \((d-c-1)R\) earlier rounds. Continue on this history with \(i\) reserved.

Otherwise each partner\textquotesingle s visited histories clipped to \(I\) form a prefix and a suffix, either possibly empty. Their membership changes at most \(2d\) times altogether. In every selected round the span of the witnesses on \(i\) crosses a change. If it did not, every partner would be present throughout that span, leaving no spare name. One cut lies in at most \(d\) spans. In each crossing round two consecutive updates in construction order have witnesses on opposite sides. Their common name lives across the cut and is different for each round. This accounts for only \(2d^2<R\) rounds, a contradiction.

\subsection{Trace lemma}\label{trace-lemma}

After each download record the set of live names. Resolution and erasure preserve truth between downloads, so a trace would satisfy the final empty clause. Conversely store a CNF for the possible assignments on the current bag. Before moving, eliminate each forgotten name by adding all its nontautological resolvents and erasing clauses containing it. This projects exactly because two opposite forced values falsify a resolvent. Download the next local axioms, and finish by eliminating everything. At most \(3^t\) clauses are possible on \(t\) names, so each bag costs \(2^{O(t)}\) steps.

\section{How to combine alternatives}\label{sec:3}

Here we work with actual Boolean variables. A separate bank of tracks for each alternative lets us delay its use until any prescribed integer budget. Ordering the switch occurrences in blocks permits both a linear scan and logarithmic access to any one clause.

\textbf{Substitution theorem.} Write \(B(d)\) for the number of clauses of the track control on \(d\) names. The elementary construction has \(B(d)=O(d^5)\). Choose any finite nonempty list of sparse contradictions \(F_i\) with \(m_i\) clauses and integers \(k_i\ge 200\). Sparse here means at most three literals per clause and at most three occurrences per variable, allowing shorter clauses. Write \(s_t\) for the minimum number of bags in a traceless schedule and \(T_t\) for minimum resolution steps including downloads and erasures, with infinity for infeasibility. We can construct in polynomial time in \(\sum_i(m_i+k_i)\) a minimally unsatisfiable sparse \(H\) with \(M=O(\sum_i(m_i+B(k_i-1)))\) clauses and

\[ \min_{i:k_i\le t} s_t(F_i)
 \ \le\ s_t(H)\ \le\ T_t(H)
 \le\ C M + C\min_{i:k_i\le t}\bigl(T_{t-100}(F_i)\log_2(m_i+2)\bigr)
 \qquad(t\ge 100).\]

An empty minimum is infinite. In particular, no proof exists below the first threshold. If every \(V(F_i)\le k_i-100\), the minimum is exactly the first threshold. A final alternative of two opposite units gives \(\Theta(M)\) steps as soon as its threshold is reached. Repeated downloads, rather than the size of the set of derived clauses, are essential here.

\textbf{Construction.} Take disjoint names and remove pure variables and tautologies. Restricting a proof by assigning a pure literal true cannot increase its cost: discard satisfied lines and carry a subclause for each remaining line, using the surviving parent if the pivot disappears. Delete repeated literals. For an empty clause use opposite units, with constant overhead. These simplifications only increase the schedule lower bound. Start with two shared switches \(a,b\). For each \(i\):

\begin{itemize}
\tightlist
\item
  Take the tracks of \(P_{k_i-1}\) with the final denial removed. Use the final value of the last updated track as output \(q_i\). The track lemma is unchanged on changing the denied track since its path also covers all rounds. Make each source conditional on \(a\).
\item
  Write each clause as \(\ell_1\vee\ell_2\vee\ell_3\), repeating a literal if needed. Give it three private names and require \(p_1\vee p_2\vee p_3\). For \(j=1,2,3\) include \(p_j\land h_j\to\ell_j\) with \((h_1,h_2,h_3)=(q_i,b,q_i)\).
\end{itemize}

Here is the reason for the three choices. With both controls on, some choice must be true and its literal must hold. With \(q_i\) off we can always take the first choice. With \(b\) off we can always take the second. This is how the same group can disappear completely or expose exactly the clauses of \(F_i\).

Give each main clause \(C\) a fresh test bit \(t_C\) and add \(t_C\to\neg\ell\) for each literal \(\ell\) in it. Use two chains, one for each of \(\bigvee_C t_C\vee a\) and \(\bigvee_C t_C\vee b\). Use private successive prefix bits, with clauses \(\neg p_{j-1}\vee t_j\vee p_j\) where \(p_0\) is true and the last \(p_j\) is the designated switch. Thus all tests are impossible, the switches are forced and all the outputs are forced.

\textbf{Minimality.} Breaking one chain allows just its switch off. If \(a\) is off take all tracks zero. If \(b\) is off take all tracks one. Every clause then has a private choice at an off switch. For deletion of a main clause or one of its test implications, turn on its test alone, allowing both switches to be chosen freely. We must falsify all its literals or make just the spared literal true, respectively.

\begin{itemize}
\tightlist
\item
  For a track update use both switches off. Set just the two parents true, just the other parent true if sparing a parent literal, or all tracks true if sparing the head. No other update uses that same pair. For a source take \(b=0\), choose \(a\) and that source as needed and set every other track variable true.
\item
  For a choice disjunction use both switches off and zero tracks. For an implication guarded by \(q_i\) set \(a=b=0\), using all zeros or all ones on its tracks to realize the required output. For one guarded by \(b\) keep \(a=0\) and all tracks zero. Set the indicated choice and original variable as required. If the spared literal is the negated choice, the choice is false. Turn on one sibling at the other, disabled switch to satisfy the choice disjunction. Otherwise the choice is true and both siblings can be off. Every other clause still has a choice at an off switch.
\end{itemize}

\textbf{Sweep lemma.} Give each occurrence a separate copy. Direct a path from all positive occurrences through a central representative to all negative occurrences, one copy per node. A positive literal moves forward by resolution, a negative one backward. Equal values lift any model. Conversely a true positive copy forces the center true and a false negative copy forces it false. Deleting an original clause therefore still has its witness. To delete an incoming implication choose a positive occurrence upstream. Take the deletion witness of its clause and change the upstream copies to true. This repairs that occurrence without hurting a negative one. For an outgoing edge set the downstream copies false using a negative occurrence there. No empty branch is needed.

For \(a,b\) the chain ends at the central copy \(u_0\). The path is

\[ u_s\to\cdots\to u_1\to u_0\to v_1\to\cdots\to v_s .\]

Resolve the two central links to get \(u_1\to v_1\). Two resolutions per pair extend \(u_j\to v_j\) to the next pair. For \(q_i\) put the final head at \(u_0\) and its matching negative test copy \(v_0\) just after \(u_0\) and begin with this link. In either orientation the test bit implies the opposite of the switch literal of the main clause, after walking along the matched implication. Eliminate its other literals against their test implications through the bounded paths. This gives the negative test unit in constant space and advances one chain link. Keep the current pair implication. Run each chain separately. On bounded paths order the negative uses in the forward computation first, so a positive unit need only advance, never return.

Use this positive-to-negative splitting, with paths for low-degree names and the trees specified below for switches. Every track variable occurs with both signs because a main occurrence has a matching test occurrence. The deletion witnesses for implications on a path therefore apply. The same holds for the chains and tests. At the final update the output must have no later use as a parent. Choose the very last head of the sweep.

\textbf{Lower bound.} Return to the middle budget of our example. In the first two groups replace \(p_j\) by \(\ell_j\). The choice clause becomes the original clause, and each implication is true. In the third group we need to turn off just one control. This time the replies can vary as the proof changes its memory.

In general, project copies back to their names, turn both switches and both chains on, and turn every test off. For \(k_i>t\) use a trace for \(P_{k_i-1}\) on the projected bags, including its denial. Thus \(q_i\) is false whenever visible. Fix the first choice true and the others false in each clause of this group, with all original variables fixed arbitrarily. For \(k_i\le t\) set all tracks true, replacing each choice by the original literal that it guards. The only remaining tests are on these \(F_i\). Project each bag to their variables, charging one underlying name per visible choice or original variable. If all such schedules have traces they lift simultaneously, since the groups are disjoint and every substitution is by a constant or a literal. Hence one available group requires at least its own minimum number of bags. This also proves infeasibility below every threshold.

\textbf{One layout for scans and random access.} Keep \(a\) on the ordered path of the sweep lemma. For each \(q_i\) use the central pair of that lemma at its final update. For \(b\) use the chain conclusion as center, followed by matched ports for the groups. On the positive side put one fresh port per group on a path pointing to the center. On the negative side put the matching ports in the same order outwards, with arrows pointing away. Join the center to the first negative port. Each pair of corresponding ports inherits its implication from the preceding pair by two resolutions, exactly as in the sweep. Park a positive \(b\) unit at any negative port by walking from the center once.

The pairs for a group and one high-degree name (\(b\) or \(q_i\)) attach to its two ports or to the central pair of \(q_i\). Partition them in order into blocks of \(h_i=\lceil\log_2(m_i+2)\rceil\), except possibly a shorter last block. Connect the positive ends of the blocks to the positive port by a balanced binary tree pointing inwards and the negative ends to the negative port by its outward mirror. Use a single attachment edge on each side, then branch. Inside each block use the two paths of the sweep lemma, with pair one nearest the tree. On \(q_i\) the attachment edge and the central edge leave room for its single main or test occurrence. Every port has at most two spine edges and one attachment. All split names therefore still meet the limit of three. Omit empty branches. Deleting an inward edge frees a positive leaf upstream, deleting an outward edge frees a negative leaf downstream. The same assignment changes as in the path proof repair the corresponding occurrence. Equality still lifts every lower-bound trace.

In both chains group the tests first by high-degree name and then by group and pair. Process the central pair of each \(q_i\) first. No main clause uses two high-degree names. Keep the port implication. At the start of a block extend it one edge at a time on both sides to the first pair, erasing intermediate implications immediately. This costs \(O(h_i)\) steps and constant space. Finish the block by the sweep lemma at constant cost per pair. For a total of \(s_i=O(m_i)\) pairs the total is \(O(s_i+h_i)\), even with a short last block. Across all groups each chain costs \(O(M)\). Here \(m_i\) may be taken after simplification for the layout, only improving the stated logarithm.

\textbf{Using a group.} At \(t\ge k_i\) derive \(a\) and carry it along its path through the desired sources. Erase the old copy at each move. With \(k_i-2\) source units already stored the last move still fits. Sweep the \(k_i-1\) tracks with one spare slot. Keep \(q_i\) at its central positive occurrence. Derive \(b\) afresh and park it at the group port. For any requested axiom use its choice disjunction and three implications. Reach each negative switch occurrence in \(O(h_i)\) steps from the parked units, keeping these units for reuse. All other paths needed in one replacement have bounded length. Walk one literal at a time to its representative. Besides the simulated proof one needs the two parked names, the three choices, three original names, a current and a next copy and the endpoints of a constant number of implications. The 100 spare names suffice. Inferences and erasures on representatives cost one step each. Thus a proof with \(D\) downloads and \(N\) other steps costs at most \(O(M)+O(D h_i)+N\) after simplification. Preliminary restrictions can be simulated within the original step count, giving the displayed bound. If only ordered access is needed, a single path per switch with no blocks also gives linear scans.

\section{Projecting steps, including time spent erasing}\label{sec:4}

The schedule bound loses the cost of computing inside a bag. The following projection keeps that cost. For the very same construction,

\[ \max\{M,\min_{k_i\le t} T_t(F_i)\}\ \le\ T_t(H).\]

This is useful even when one bag can test the whole of an available formula. We count a configuration as a set. A step adds or erases one clause. Equal copies of a clause require only one representative.

\textbf{Changing substitutions.} Take a moment to distinguish two claims. The unavailable control may have no single assignment that keeps it off. What we have is a sequence of local assignments that agree for every name retained across a step. This is enough because a clause can remain in memory only if all of its names do.

Apply the lower-bound substitution to the live sets after \textbf{all} steps. It is a literal or constant map on names in each bag, agreeing on intersections. Each unavailable track group has a trace by the track lemma for the whole prescribed sequence of bags. This is why its values can change only when the name is absent. Every downloaded clause maps to truth (including tautologies) or to an axiom of one available group. In particular a one-way copy implication becomes true. No assertion that an arbitrary satisfying assignment must make copies equal is needed.

For each held clause with nontrivial image retain a proved subclause of that image. Erase the representative when its last use as such ends. A clause retained across steps cannot change its image. Downloads need at most one download. For a resolution with nontrivial conclusion image \(U\), the images of the two remainders lie inside \(U\). If the pivot becomes constant, use the premise whose pivot literal is false. If one premise becomes tautological under a literal map, its pivot literal must be complemented in its remainder. The \textbf{other} premise then maps inside \(U\). Both cannot be tautological since \(U\) is not. Otherwise use either subclause already inside \(U\), or resolve the representatives on the mapped pivot. The result lies inside \(U\).

Thus each step costs at most one step and the live set only shrinks under the map. Empty remains empty. In a proof from disjoint groups every nonempty clause comes from a single group since resolution requires a shared pivot. Stop at the first contradiction and keep that group alone. Clauses surviving the preliminary simplification belong to the original formula. If the original had an empty clause its time was already one. Minimality gives the other lower bound.

\textbf{Ordered downloads.} Fix any list of distinct axioms of one available group in advance. Order the negative occurrences of each of its two switches by that list and by slot within a clause, placing unused slots last. This affects neither projection nor the cost of testing all clauses. Carry one unit cursor per switch through the requested slots. Start each block from the parked unit in \(O(h_i)\) steps, then use one edge per advance in that block. Each axiom takes constant additional work. Loading the whole list costs \(O(M)\) in total, including erasures, with constant temporary space. The list can be interleaved with computation on the representatives. Only the order of the distinct downloads needs to be known when building the formula.

In particular if \(F_i\) has \(n_i\le t-100\) names and \(k_i\le t\), choose any order, load all its clauses and retain them. Then

\[ T_t(H)\le O(M)+T_\infty(F_i).\]

Run the unrestricted proof on those representatives, omitting erasures and repeated downloads. All names fit. This also explains how the endpoint can be linear even when arbitrary repeated downloads in this layout are charged logarithmic time.

\section{Designing a cost that survives extra memory}\label{sec:5}

A schedule can use its spare names to avoid reopening a record. We therefore price a computation by how often it must \textbf{open} records. If an outer computation has to open a record many times, we can make it pay for an inner computation on each opening. The next identity accounts for the possibility of keeping some inner records open throughout. This discount determines the long interval of budgets in the theorem.

\section{Count openings, not snapshots}\label{sec:6}

Consider finite constraint problems with a finite nonempty alphabet, unrestricted single variables and binary tests on distinct variables. In a schedule of bags of at most \(s\) variables require every test contained in each bag. A trace assigns a value to every uninterrupted lifetime of a variable and passes all tests. Let \(A_s\) be the fewest lifetimes in a schedule without a trace, or infinity if none exists. A schedule of length \(t\) has at most \(st\) lifetimes. Conversely remove empty bags and bags contained in a neighbor until none remain. Each removal can only make finding a trace harder, and never increases openings. Every remaining bag opens a lifetime, so a minimum can be realized in at most \(A_s\) bags.

Equivalently view the instance \(I\) and value template \(D\) as relational structures. Then \(A_s\) is the minimum number of vertices of a structure \(H\) of pathwidth at most \(s-1\) mapping homomorphically to \(I\) but not to \(D\). Make one vertex per lifetime and insert the tests seen in each bag. Conversely replace each vertex in a path decomposition of \(H\) by its image in \(I\). This can merge lifetimes, never increasing their total. A trace pulls back to a solution on \(H\). This identity also works for larger arities. Compare \href{https://lmcs.episciences.org/2275/pdf\#page=7}{Dalmau, Section 5} for the existence correspondence.

\subsection{Exact substitution}\label{exact-substitution}

Replace each variable \(v\) of a root instance \(I\) by a private copy of an instance \(J_v\). The new variables are the child variables. A value is either a tagged child value or a tagged root value. Within a child require on every pair that either both values are child values passing the local tests or both are the same root value. Across children require the root tests only when both values are root values. This is the two-level form of the lexicographic product, allowing unequal children. Use a common child alphabet by decoding it onto each local alphabet with a fixed surjection. This preserves traces in both directions, choosing one preimage per lifetime.

For a lifetime \(P\) of \(v\) in a root schedule write \(b(P)=\min_{t\in P}|B_t|\). For the substituted instance the exact price is

\[ A_s(I[J])=\min_{\text{traceless root schedules of cap }s}
        \sum_P A_{s+1-b(P)}(J_{v(P)}).\]

Run each child proof at the least crowded instant of its parent\textquotesingle s lifetime.

\textbf{Lower bound.} Insert the intersection between adjacent bags. This preserves traces and opening counts. For each child take the maximal intervals when it is present. A leaf persists across each adjacent pair of times within such an interval. Call the interval active if its own schedule admits no child-valued trace. On an active interval a trace must therefore use a single root value. Keep in each bag of a root schedule precisely the active children. A root trace would lift, using the same root value throughout each active interval and any child solution on each inactive interval. Hence the root schedule is traceless. Each active interval is one root lifetime. Throughout it at least \(b(P)-1\) other child variables are present, so the child schedule costs at least the displayed price. No child lifetime is charged twice.

\textbf{Upper bound.} For every root lifetime choose a minimizing instant and a shortest-opening child witness at its indicated capacity. It can have nonempty consecutive bags with nonempty intersections, since an empty intersection splits a schedule into independent pieces, one already traceless. Wait with a single variable from the first bag, run the witness, then wait with one from the last bag. Within each root bag run all assigned witnesses in sequence while the others wait. Preserve one representative of every continuing child across bag changes. This opens exactly the charged lifetimes. Every child must now use one root value throughout its lifetime, so the tests recover the impossible root trace. If no finite sum exists the lower bound already suffices.

\section{Spending each extra record}\label{sec:7}

Here is the binary test used at each level. Take a finite automaton with a fixed alphabet and shortest rejected word of length \(m\), possibly infinite. On a path \(P,S,C,T,Q\) attach a directed triangle \(C,U_a,V_a,C\) for each letter \(a\). Each record includes a color, which must flip on every edge. The outer edges pin the records at \(S,T\) to a special symbol \(*\) apart from color. On the other arcs the ordinary rules are entry from \(*\) to an initial state at \(C\), a transition on \(a\) at \(C\to U_a\), copies on the rest of its triangle and exit from a final state at \(C\) to \(*\) at \(T\). Allow two further record symbols. Every nonouter arc accepts a minus at its tail or a plus at its head, still subject to the color test.

With two places, walking the path and spelling a rejected word on the triangles costs \(4+3m\) edge bags. A trace could never enter minus from the start or leave plus before the finish. It would accept the word. For the converse delete bags testing no edge, collapse repeated edges and split at disjoint neighbors. These operations only make traces harder to find. In each piece record the common vertex at each boundary. Consecutive equal vertices keep one value. A step with only one boundary vertex tests the projection of its edge there. This is unrestricted except for the outer pins, by the escape symbols.

What remains is a path of occurrences, even if the same vertex recurs. Alternate colors. At a turn give each free source minus and each free sink plus. A directed segment with either end free can propagate that escape along its interior. With both ends pinned it goes from \(S\) to \(T\), hence spells a word. The segment and its two pin tests use four edges plus three per letter. If there are fewer than \(4+3m\) bags, each such word has an accepting run. The runs agree at the pins, giving a trace.

For use below one can reject just the list of all \(S\)-bit numbers in increasing order, each written twice, low bit first, with fixed delimiters. Accept a formatting error, wrong endpoint, disagreement of copies, or a wrong increment including wraparound. For a mismatch guess a position, save one bit and count to the corresponding position. For increment also keep the carry from the lower bits. Format uses a position counter and a finite state. The same check recognizes errors in a deterministic machine history on \(2^r\) cells. Require one marked head per configuration, the initial tape and a final accepting state. Guess a cell, save its neighborhood and check the next symbol there by the local transition rule, using fixed end markers and disallowing a successor to a halted state. These tests use \(O(r)\) record bits and have uniform polynomial-size transition circuits using \(O(r)\) live bits for \(S\le 2^r\). Thus a rejected word exists exactly on acceptance in the machine version.

Take a sequence of such graphs \(I_1,\ldots,I_h\) with fixed alphabet of letters, allowing different automata. Here a whole vertex record counts as one variable. Let \(a_i=A_2(I_i)\). If the shortest rejected word has length \(m_i\), then \(a_i=5+3m_i\), including infinity. Indeed the edge traversal opens one initial vertex plus one per edge. Conversely trim off components separated by empty intersections until one traceless component remains. After removing contained bags, the first bag needs two variables and subsequent bags need at least one new opening. At three variables the color triangle already fails.

Let \(F_i\) have root \(I_i\) with a copy of \(F_{i-1}\) in every child. Use \(F_1=I_1\). Write \(U_i(s)=A_s(F_i)\). Then \(U_i(1)=\infty\), \(U_1(2)=a_1\), \(U_1(s)=3\) for \(s\ge3\) and for \(i\ge2,s\ge2\),

\[ U_i(s)=\min\{a_i U_{i-1}(s),
              2 U_{i-1}(s)+ U_{i-1}(s-1)\}.\]

If all bags have size at most two, the first price is attainable when finite by inserting singleton bags between edge visits and at the ends so each lifetime has a moment alone. Otherwise three lifetimes meet. At most two of these can ever be alone, since only a uniquely earliest start or latest finish can be alone on its side of the meeting. This gives the second lower bound. Attain it with triangle bags \(\{x\},\{x,y\},\{x,y,z\},\{z\}\), omitting that option at \(s=2\).

Consequently the minimum feasible budget is exactly two plus the number of universal automata. For finite \(a_i\), let \(P_s\) be the product remaining after removing the largest \(\min(h,s-2)\) factors. Then for \(s\ge2\),

\[ P_s\le U_h(s)\le 3^h P_s .\]

In the recurrence the second price lies between \(U_{i-1}(s-1)\) and three times that quantity. Induct, choosing whether to delete \(a_i\) or keep it. At \(s\ge h+2\) the price is exactly \(3^h\) since every factor is at least three. Opening counts here are exact. Boolean proof lengths below have conversion losses.

\section{Sparse Boolean formulas at growing budgets}\label{sec:8}

Let \(r\) be large and take \(h=\lfloor\log_2 r\rfloor\). At every level use the same graph for a machine on \(2^r\) cells, with a fixed alphabet of letters. There are polynomially many leaf variables and pairs, since the branching factor is constant. One leaf stores a level and one record, \(O(r)\) bits in total. Decode spare codes to any valid value. Each pair test has a polynomial-size circuit evaluable in \(O(r)\) space. Look at the highest level at which the two leaf addresses differ. If either label is higher they must agree. If both are at that level, test that edge. Otherwise there is no constraint. Cell indices need \(r\) bits, and the initial tape can be tested one position at a time for an input of length at most \(r\). All circuits are constructible in polynomial time.

\subsection{How to move the site of a test}\label{how-to-move-the-site-of-a-test}

Choose a large square \(m\). Each of twelve layers has \(n=Dm\) symbols for an absolute constant \(D\). A symbol uses \(B=10^6\) bits. Read its weight modulo \(101^2\) as two base-101 digits \(a,b\). If at least \(101^2\) bits are free we can set both digits arbitrarily. When at most \(85\%\) of a layer is held, more than \(n/10\) symbols are free since each other symbol costs at least \(B-101^2\) bits.

The first digits locate a failed equation in \(Ma=e_1\) over the field of order 101. Take the eight-move walk on \(m\) sites of \href{https://www.cs.huji.ac.il/~nati/PAPERS/expander_survey.pdf\#page=65}{Hoory, Linial and Wigderson, Theorem 8.2}. Make it half lazy and take a fixed power to put every nonconstant eigenvalue in absolute value below \(1/16\). For every labeled 80-site walk and every list of 80 coefficients summing to zero use the corresponding combination of site vectors as a column of \(M\). Keep repetitions. Each row has constant support and columns sum to zero. Edge differences occur among them, so we can realize each residual \(Ma-e_1=-e_i\).

For any set \(J\) of at least \(n/10\) free columns there is a set of more than \(3m/4\) sites between which we can move the residual. Indeed take a vector orthogonal to those columns. If no value occupies more than \(4/5\) of the sites, a random walk is monochromatic with probability at most \((4/5+1/16)^{79}\). Restricting the walk operator to a class of fraction \(f\) gives norm at most \(f+1/16\) by separating the constant projection. Multiply the resulting power bound by \(f\) and sum. On any other walk a random column has zero pairing with probability \(1/101\). The total is below \(1/10\), impossible.

Group sites by equality on the entire orthogonal space. If all groups have fraction at most \(3/4\), fix a site and choose a uniform orthogonal vector. Other groups agree with its value on an expected fraction at most \(1/101\) of all sites. By Markov the site is in a value class larger than \(4/5\) with probability at most \(20/101\). Averaging over sites contradicts the preceding paragraph. In the largest group all differences therefore lie in the span of the free columns. Each such site has a free symbol in its row.

Use a second linear map on the \(b\) digits, constructed next, to carry data independently. Sum its twelve output vectors and decode each coordinate as one just when it equals one. A location specifies a failed row in each layer. Some location is always active by the column sums. For each leaf pair and each pair of locations use a private circuit checking the decoded relation. Impose its gate clauses and true output only when both locations are active. Enumerate the constantly many settings of the indicated rows that activate them, prefixing each clause by the exclusion of that setting. Use private copy gates at inputs and evaluate any input literal fixed by the guard. This keeps width constant and the number of copies polynomial. The failed equations only select checks.

\subsection{Reducing width without exposing the data}\label{reducing-width-without-exposing-the-data}

For each clause of length \(a>3\) make \(2a\) row paths and \(2a\) column paths, each with \(2a\) vertices. Join the two vertices at each crossing by a path of two edges. Label the new midpoints in each row by all the literals twice. Bits on edges must have even incident parity at each vertex except one fixed path vertex, which requires odd parity. Forbid every wrong local pattern by its full exclusion. At a midpoint append the label literal to each exclusion. Width is at most three. Summing equations forces some label true. Conversely a path of ones from the odd vertex to a true port suffices. Sweep one row at a time while keeping the original bag, including all incident column edges and both edges of each crossing path on that row. Each edge has one interval and at most \(10a\) extra bits are needed.

Conversely replace at least \(a\) held private edges of a square by the clause support and discard fewer. This never enlarges a bag. At a light time with fewer than \(a\) edges, more than half the rows and columns have their paths and crossing edges completely free. The free rows communicate along a free column. Add an empty bag at each end. Between successive light times pick a common free row and a port there with a true label throughout the intervening heavy bags. The support is held throughout, so one such label suffices. With no intermediate bag use any label. Keep a single parity defect at the chosen port. Move it at each light time along free edges by flipping the path. The defect cannot be tested there since its two edges are free. This lifts the projected trace.

Finally split occurrences around a directed implication cycle. One copy per occurrence has at most three uses. Equal values lift traces. Conversely retain one representative per original variable and check the at most three required copies of a clause by walking their cycles with both ends retained. Each walk forces agreement. At most five extra places suffice, with polynomial time per bag.

\subsection{Linear size per primary block}\label{linear-size-per-primary-block}

Use the twelve layers of the private-test construction. There is one change needed to take \(W=\Theta(r)\), the number of primary bits of a leaf. In the data map encode \(R=O(r)\) field elements by a linear code of length \(O(r)\) over the field of order 101 with fewer than a tenth zero entries in every nonzero word. Here are elementary uniform details.

Group the elements in strings of \(u=\lceil\log_{101}(100(R+1))\rceil\) as coefficients of a polynomial over the field of size \(101^u\). Evaluate at \(q=100\lceil R/u\rceil\) distinct points. Fewer than \(1/100\) of the evaluations can vanish. For each value use the same linear inner code of length \(200u\) over the base field. Independent uniform columns give at most

\[ 101^u\binom{200u}{10u}101^{-10u}<1\]

as the expected number of nonzero messages with at least \(10u\) zeros, for example by \(\binom{200u}{10u}\le(20e)^{10u}\). Choose columns successively minimizing the conditional expected count. Enumerating all messages, trial columns and binomial tails is polynomial in \(R\). Repeat the concatenated code to the length \(n=Dm\) of a layer, taking a sufficiently large constant multiple of \(r\) for the square \(m\) (round upwards). A partial copy costs less than another \(1/100\) in zero fraction. Transpose to obtain the data map. Every set of at least \(n/10\) columns spans, as otherwise some nonzero message vanishes there.

\subsection{Transfer, including gates retained from earlier tests}\label{transfer-including-gates-retained-from-earlier-tests}

Write \(w\) for the fixed clause width before the parity conversion and \(d=10w+5\). With \(W=12Bn\) as in the simulator, for any integer \(2\le s\le h+2\) we have the following two implications for the final formula.

\begin{itemize}
\tightlist
\item
  If \(U_h(s)\) is finite there is a proof at cap \(sW+\lceil W/100\rceil+d\) with at most \(U_h(s)\operatorname{poly}(r)2^{O(sW)}\) steps. Use a minimum witness. Keep its primary blocks, inspecting all pairs of present leaves and all location pairs in succession. Decode a coordinate by a running sum and evaluate with the stated work space. Enlarge the constant in \(m\) to fit that work in \(W/100\). The parity conversion costs \(d\) more live variables.
\item
  Every traceless schedule with fewer than \(0.70(s+1)W\) live variables has at least \(U_h(s)/s\) bags, hence every such proof needs that many downloads. Indeed project a schedule with \(t\) bags to at most \(t\) bags before the parity conversion. Declare a record present when more than \(0.70W\) primary bits are held. At most \(s\) are present. A trace downstairs would lift to an actual trace by the following check of the growing budget. Thus the record schedule is traceless and opens at most \(st\) lifetimes.
\end{itemize}

At every absence of a leaf at least two of its layers are below \(85\%\) occupancy. Move two such defects, resetting the record as needed. Each interval of one layer between moves has more than \(m/2\) possible defect locations. The forbidden list on the two moving layers, from all held private gates of all incident copies, now has size \(O(hm)\) rather than \(O(m)\). This counts held bits, irrespective of the total number of circuits. For the row pair just before and just after each move forbid this list. Each interval meets at most two such pair restrictions. Delete options with more than \(m/10\) forbidden partners on either incidence. Each deletion against the original lists costs \(O(h)=o(m)\) choices. Greedy assignment now succeeds, since two assigned neighbors exclude at most \(2m/10\) surviving options. At each absence change the two selected layers while preserving every held bit. Move their defects to the chosen rows and set the data sum to the next required record, using the spanning property. Initialize at the first needed record. A changing defective row has a free symbol, so its full guard cannot be tested at the absence. During joint presence assign the active circuit its evaluated values. The blocks are then fixed. No private gate of an active copy can remain held across an absence by the two forbidden-pair tests. Extend its values along each lifetime and fill unused gates arbitrarily. This gives the trace. No inverse code is computed by the proof.

\subsection{Consequences}\label{consequences}

Put \(k=2W+\lceil W/100\rceil+d=\Theta(r)\). The explicit list length \(L\) is polynomial in \(r\). Locations use twelve indices per endpoint, each gate has a constant width guard, and the parity conversion is polynomial. There is always a contradiction, even when the machine rejects, by the triangle recursion at \(h+2\).

\begin{itemize}
\tightlist
\item
  For an EXPSPACE computation take \(r\) a sufficiently large polynomial of the input length. Acceptance gives a rejected word and a proof at \(k\). Otherwise every \(a_i\) is infinite and \(U_h(h+1)=\infty\). Thus a proof needs at least \(0.70(h+2)W\) variables. The branching factor, evaluator and polynomial size exponent can be fixed by using one complete language. Thus it is EXPSPACE-hard to distinguish price at most \(k\) from price at least \(0.70(h+2)W\) on these explicit lists.
\item
  For the counting machine with \(S=2^r\) all \(a_i=2^{\Theta(2^r)}\). Every proof below \(0.70(h+2)W\) needs at least \(a_1/(h+1)\) downloads. At \(k\) there is a proof with at most \(a_1^h\operatorname{poly}(r)2^{O(k)}\) steps. Throughout the interval from \(k\) to \(c k\log k\) the minimum is therefore \(2^{2^{\Theta(k)}}\). At \((h+2)W+\lceil W/100\rceil+d\) the \(3^h\) witness gives \(2^{O(k\log k)}\) steps.
\end{itemize}

The second family stays hard with two extra variables, twice the budget, or any fixed multiple. Its actual minimum lies between \(0.70W\) and \(k\), since a one-record bag never tests an edge. The reachable-state count in the \hyperref[a-characterization-with-a-shift-in-the-starting-budget]{characterization with a shifted budget} gives a doubly exponential upper bound even at that minimum. Thus the plateau starts at the actual minimum. The Boolean conversion does not locate the last slow budget exactly.

\section{Prescribing a time profile and hiding the minimum}\label{sec:9}

\textbf{Prescribed times.} For every sufficiently large \(k\) choose an integer \(k\le K\le c k\log_2 k\) and any nonincreasing sequence of integers \(k\le D_t\le 2^{c k}\) for \(k\le t\le K\). There is one explicit minimally unsatisfiable sparse formula of \(k^{O(1)}\) clauses with minimum variable space exactly \(k\) and

\[ \log_2 T_t=\Theta(D_t)\quad (k\le t\le K),\qquad
 T_{K+1}=\Theta(M).\]

Here \(M\) is the number of clauses. For \(K=o(k\log k)\) and \(D_K/k\to\infty\), the logarithms are \((1+o(1))D_t\) uniformly.

Use the same block size in all alternatives. Take \(r=\lfloor c_0 k\rfloor\) for a sufficiently small fixed \(c_0>0\), so the two-record budget including conversion costs is at most \(k-100\). Keep \(W=\Theta(k)\) and \(h=\lfloor\log_2 r\rfloor\). Decrease \(c\) so that \(K/(0.70 W)+2\le h/2\) and \(c<c_0/2\). For the alternative opening at \(t\), at every level use an automaton rejecting exactly one counting word with \(S=\lceil D_t/h\rceil\) bits per counter. The two-copy check works for arbitrary \(S\): use a position counter modulo \(S\), compare to \(S-1\) instead of detecting binary overflow, and isolate unused record codes. The word lists all \(2^S\) values with two copies and delimiters. Hence \(\log_2 a_i=S+O(\log(S+2))\). Record tests still use \(O(r)\) space and polynomial description length. Take a last pair of opposite units at threshold \(K+1\).

At budget \(t\) use its own alternative with the two-record witness. The logarithm of the upper bound is at most \(h S_t+O(h\log(S_t+2)+k+\log M)\), where \(S_t=\lceil D_t/h\rceil\). For the lower bound take \(s=\max(2,\lceil t/(0.70 W)\rceil)\). All available alternatives \(i\le t\) have \(S_i\ge S_t\). Hence

\[ \log_2 s_t(H)\ge (h-s+2)S_t-\log_2 s.\]

This gives both estimates since \(s\le h/2\) and in the second regime \(s=o(h)\). Every proof downloads every clause by minimality. The alternatives implement different ways of reaching a contradiction. The result concerns the best proof, without requiring a single algorithm to speed up in place.

\textbf{Decision version.} Use just the machine alternative at \(k\) and the opposite units at \(K+1\), for \(K=\lfloor c k\lfloor\log_2 k\rfloor\rfloor\). Choose \(k\) polynomially large in the machine input so that \(r\) suffices. On acceptance the minimum is exactly \(k\). On rejection it is exactly \(K+1\) by the infinite record price. Both cases have an explicit linear proof at \(K+1\), constructible in polynomial time independently of the answer. Thus even when this proof is supplied and every clause is necessary, distinguishing the two minima is EXPSPACE-hard. Write \(L\) for the total encoding length including the supplied proof. It is polynomial in \(k\), while the ratio of the two prices is \(\Theta(\log k)\). A polynomial-time \(o(\log L)\) one-sided approximation (output between the minimum and the factor times it) would contradict the space hierarchy.

The threshold problem is in EXPSPACE as well. With \(N\) names a bag and its reachable relation take \(2^{O(N)}\) bits. Adjacency can be tested in that space by projecting and filtering the table. To decide reachability, enumerate candidate midpoints and recurse on the two halves in sequence. The logarithm of the state count bounds the recursion depth by \(2^{O(N)}\), so the product of stack depth and storage per level is still exponential.

\subsection{What if we reveal the minimum?}\label{what-if-we-reveal-the-minimum}

We can hide the output of an exponential-space computation in a \textbf{finite} time, even when the minimum is given and one more place buys a supplied linear proof. The constructor need never learn the output. Make a machine compute it and then use the answer to choose the number of bits in a counter.

\textbf{Hidden profiles.} Fix a sufficiently small absolute \(\delta>0\), put \(q=\lfloor\delta k\rfloor\) and take \(1\le b\le k/100\). For \(0\le j<b\) let a fixed deterministic program on \((x,k,b,j)\) compute integers \(D_j\) in space \(2^q\), with \(|x|\le q\). Suppose

\[  2^{2q}\le D_{b-1}\le\cdots\le D_0\le 2^{3q}.\]

For all sufficiently large \(k\), in polynomial time in \(k\) we construct a sparse minimally unsatisfiable formula of minimum \(k\) and a linear proof at \(k+b\) such that

\[  D_j-O(1)\le \log_2 s_{k+j}
          \le \log_2 T_{k+j}\le D_j+O(k).\]

Even if we allow arbitrary semantic consequences of the held formulas alone between downloads, the logarithm of the minimum number of downloads obeys the same outer bounds. Indeed the board before the next download follows from the board just after the previous one. A trace agreeing on shared names therefore still satisfies each successive board, even if new names appear. The upper bound already uses ordinary resolution.

\textbf{Proof.} Take \(h=1\) in the sparse simulation. Its transfer still holds since the proof only needs \(h=O(\log r)\) for the number of leaves and the forbidden pairs. Choose \(r=\Theta(k)\) so that the primary block has \(W=(0.49+o(1))k\) bits. This is possible since the square \(m\) in the construction is a fixed multiple of \(r\) up to \(O(\sqrt r)\) rounding. Fix the simulator for a universal machine and then take \(\delta\) small enough that \(4q<r\). The point of the shorter interval is that

\[  2W+\lceil W/100\rceil+d \le k-100,\qquad
  k+b < 0.70\cdot 3W .\]

Thus \textbf{two records} suffice for an upper bound and only two can be charged in the lower bound at every budget in question.

For alternative \(j\) use the history test on \(2^r\) cells. After computing \(D_j\), the machine allocates \(D_j\) bits and counts from zero through overflow before accepting. The computation before allocation takes at most \(2^{O(2^q)}\) steps by determinism and the configuration count. Allocation and each increment cost at most polynomial time in \(2^r\). Thus the shortest rejected word, the accepting history, has length between \(2^{D_j}\) and \(2^{D_j+O(r)}\), including the full tape at each step. The reduction hardwires only the initial tape data and the local transition rule.

Open this alternative at \(k+j\). The two-record price is five plus three times the word length. The sparse transfer loses at most a factor two below and \(\operatorname{poly}(k)2^{O(k)}\) above. Earlier alternatives have at least as large a prescribed price. The switch theorem now gives the displayed bounds and the opposite units at \(k+b\) supply the final proof.

\textbf{How much can one number hide?} For arbitrary \(q\)-bit outputs \(y_j\) of the program use

\[ D_j=2(b-j)2^{2q}+2^q y_j .\]

The leading term keeps the prices ordered. Subtract it from the observed log time, divide by \(2^q\) and round. Even additive error \(2^{q-2}\) in log time leaves every bit recoverable for large \(k\). This gives \(\Theta(k)\) bits per budget, optimal in order since the reachable-state bound below gives only \(O(k)\) bits per integer log time on polynomial-size formulas. This counts output bits. At fixed \(k,b\) a short \(x\) need not generate every tuple of them.

In particular computing \(\lfloor\log_2 T_k\rfloor\) at a promised minimum \(k\) is complete under one-call polynomial-time reductions for polynomial-output functions computable in exponential space. For hardness take \(b=1\) and pad \(k\) polynomially so \(q\) covers the input, a self-delimiting output and the exponent in the space bound. For membership let \(N\) count the input names. We have \(k\le N\) under the promise. A shortest proof never repeats a board. There are at most \(2^{4^N}\) boards, so binary search the integer exponent up to \(4^N\). Guess a proof strictly shorter than the indicated power of two, storing the board as a subset of at most \(4^N\) clauses and counting steps in exponential space. Duplicate copies are unnecessary since one copy can serve until the last erasure. Deterministic space simulation still costs exponential space.

\section{From the cost of reading the input to doubly exponential time}\label{sec:10}

\textbf{Explicit profile theorem.} There is an absolute \(0<c<1\). For sufficiently large \(k\) take \(k\le K\le c k\log_2 k\) and let \(D_k,\ldots,D_K\) be \textbf{any} nonincreasing sequence of integers between zero and \(2^{ck}\). In time polynomial in \(k+K\) construct one minimally unsatisfiable sparse formula of \(M=k^{O(1)}\) clauses with minimum cap \(k\) and

\[ \log_2 T_t=\Theta(\log_2 M+D_t) \quad(k\le t\le K),
 \quad T_{K+1}=\Theta(M).\]

If \(D_t=0\) then \(T_t=\Theta(M)\), also at all larger caps. This stronger assertion follows from the opposite units below and minimality. The logarithm estimate alone would allow \(M^2\) steps. If every \(D_t\le k\), one can take \textbf{any} polynomially bounded \(K\ge k\). The price \(\log M\) is necessary because every input clause must be read. This asserts precision on the logarithm, not on the time itself.

\textbf{Building the low alternatives.} For arbitrarily large \(n\) one can uniformly construct contradictions on \(O(n)\) names and clauses with at most three literals per clause and three occurrences per name for which even the smallest unrestricted resolution proof has \(2^{\Omega(n)}\) inferences. Here are details to fix the size parameters. Take a connected cubic expander of order \(\Theta(n)\) and the standard inconsistent edge parity constraints with one odd vertex. Use the four exclusions per vertex. \href{https://people.inf.ethz.ch/emo/SatSem05/Papers/BensassonWidgerson01.pdf}{Ben-Sasson and Wigderson, Corollary 4.5} gives the exponential size lower bound. There are only linearly many possible distinct downloads, so it also bounds inferences.

Explicit cubic graphs of the indicated orders follow, for example, from the degree-eight walks on \(\lceil\sqrt n\rceil^2\) vertices in \href{https://www.ias.edu/sites/default/files/math/csdm/05-06/shoory_expander_graphs_and_their_applications.pdf\#page=69}{Hoory, Linial and Wigderson, Section 8}. Use the four forward generators and keep each directed generator edge as one undirected edge with its two ports, including both ports for a loop. Replace each vertex by the cycle of its eight ports and join corresponding ports across the original edges. Put the four outgoing generator ports opposite their inverse ports, so a loop produces a chord. The spectral gap gives edge expansion by testing the indicator minus its mean. The replacement still expands: for a set of size \(a\) at most half the new order, each partial cycle costs two cuts. If fewer than \(\eta a\) cycles are partial, the full cycles number at least \((1/8-\eta)a\) and at most half the old order. Their original edge boundary loses at most \(8\eta a\) edges to partial cycles. Fix \(\eta>0\) sufficiently small.

Split repeated names by directed occurrence cycles. Setting copies equal sends each implication to truth and projects every proof back without increasing the inference count, by the subclause argument. Finally, branching on all names gives \(2^{O(n)}\) steps.

For \(D_t>k\) use the corresponding high alternative. For \(D_t\le k\) use a cubic example with \(n=\lfloor\gamma D_t\rfloor\) for fixed \(\gamma>0\) small enough that all its names fit with 100 spare at \(k\). Use opposite units for bounded \(D_t\) when needed, including zero. Use the threshold \(t\) in either case and one last pair of units at \(K+1\). The newly available input gives the upper bound. Every earlier available low input costs \(2^{\Omega(D_t)}\) when \(D_t\) grows, even unrestricted. Earlier high inputs still cost at least this much by the high-profile calculation. Step projection takes the minimum of these lower bounds. Minimality pays \(M\).

\subsection{A characterization with a shift in the starting budget}\label{a-characterization-with-a-shift-in-the-starting-budget}

This gives a precise sense in which there is no further restriction on the shape of the curve. The units of comparison matter.

For any family of contradictions of minimum live count \(k\) with polynomially many names in \(k\), even at arbitrary clause widths, put \(f(t)=\log_2 T_t\) on \(t\ge k\). Necessarily \(f\) is nonincreasing and

\[ \log_2 k\le f(t)\le 2^k+O(k\log k).\]

For the lower bound prune the proof to the ancestors of the empty clause. Every variable in those clauses must disappear at some resolution pivot, by following an occurrence to the end. At least \(k\) distinct names survive pruning, since otherwise even keeping all ancestors would refute below the minimum. For the upper bound use the reachable relations at cap \(k\). There are at most \((N+1)^k 2^{2^k}\) states for \(N\) names, encoding each sorted bag with padding. A shortest traceless schedule does not repeat a reachable state. Shorten the schedule \textbf{before} constructing the proof. Identical relations need not have identical sets of clauses. Starting from scratch, eliminate each forgotten name by all its resolvents and then erase its clauses. Whatever CNF was held, this computes the same projection without weakening. By the trace lemma this costs \(2^{O(k)}\) steps per bag at cap \(k\).

Conversely fix constants \(A,B>0\). For any nonincreasing integer list \(f(t)\) between \(\log_2 k\) and \(2^{Bk}\) on the integer budgets \(k\le t\le A k\log_2 k\), there are sparse minimal formulas with minimum \(k'=Ck\) satisfying

\[ \log_2 T_{k'+(t-k)}=\Theta(f(t))\]

simultaneously. Choose one integer \(C\) with \(c C>A+B+1\) in the explicit theorem, with \(0<c<1\). Both the vertical range and the translated budgets then fit for all large \(k\). Take the list itself for the prescribed values. The input reading cost contributes only \(O(\log k)\). All constants are independent of the list.

Consequently the rounded log times of any such family on this horizon can be reproduced to constant factors, or additive \(O(1)\) on double logs. Translation preserves every single-variable increment but changes the starting budget. This does not extract the times efficiently from an unknown input, settle the same-cap problem or classify longer horizons.

\section{One counter with a programmable memory curve}\label{sec:11}

The earlier profiles choose among several contradictions. Here there is one network of tests. More space can make a fact about the current record available across visits. Even when every such fact is available, every edge still matters.

\textbf{One-network theorem.} There is an absolute \(c>0\). For all large \(k\) and \(k\le K\le c k\log_2 k\), prescribe any nonincreasing list of integers \(0\le D_t\le 2^{\lfloor ck\rfloor}\) for \(k\le t\le K\). In polynomial time in \(k\) construct one minimally unsatisfiable formula with \(M=k^{O(1)}\) clauses, width and occurrences at most three, such that

\[ V=k,\quad \log_2 T_t=\Theta(\log k+D_t),\qquad
 T_{K+1}=\Theta(M).\]

The middle estimate is simultaneous on the list. Zero already gives \(\Theta(M)\) there. In particular \textbf{one} extra variable can give polynomial time in \(k\). One can instead ask for \(2^{\Theta(\sqrt k)}\), \(2^{\Theta(\log^2 k)}\) and linear time in the number of clauses at the next three budgets.

Here is the sense of one network, and its limitation. Before making all clauses necessary, delete any subset of the semantic edge tests. With any subset of the additional readouts and representation restrictions enabled, the possible decoded vertex assignments are \textbf{exactly} those satisfying the remaining edges. Keep the initial pin enabled for this comparison. In particular deleting any one edge restores satisfiability. The proof at each budget projects to this same core, with only the available controls active. This also explains why a projected proof must use every edge. Otherwise a deletion witness satisfies everything it uses. The same argument applies under partial availability, since disabling a readout or relaxing a pattern does not remove a witness. This does not forbid alternative derivations. The prices below the exponential scale will include the cost of locating a test, and the input length need not be close to \(k\).

\textbf{Comparison.} \href{https://people.csail.mit.edu/jakobn/research/TowardsOptimalSeparation_STOC.pdf\#page=8}{Nordstrom and Hastad, Theorem 7 and the paragraph following it} give a linear proof by switching to a different contradiction. Their constant extra allowance counts occurrences (Section 1.1). \href{https://people.cs.uchicago.edu/~razborov/files/space_vs_depth.pdf\#page=12}{Razborov, Theorem 3.3} gives a much longer hard interval. Here we prescribe the curve while keeping every test indispensable.

\subsection{One fixed network for the entire range}\label{one-fixed-network-for-the-entire-range}

\textbf{Uniform network.} For each sufficiently large \(k\) there is \textbf{one} binary constraint network, independent of the price list, for the full range \(k\le K\le c k\log_2 k\). Its graph has bounded degree. Every cycle is a triangle and distinct cycles share at most one vertex. Every edge is indispensable. The network is on records, not individual Boolean variables.

One refinement will matter. If \(K=o(k\log k)\) and \(D_K/k\to\infty\), the logarithms are \((1+o(1))D_t\) uniformly.

Here is what can vary. The budget controls choose \textbf{what to remember} about a record, when to expose the tags and how much of the auxiliary price graph to pin. They never change a semantic edge relation. As before, after deleting any subset of edges every remaining static solution extends through these choices, with the entry enabled. We do not claim that the entire printed CNF is fixed or that finding a test below the exponential scale is itself a counter computation.

\textbf{Why use only one contact?} The dense product can check a root edge between every pair of leaves in two child copies. Most such checks are redundant. Delete all but one. The lower bound still holds since a trace for more tests satisfies fewer. For the upper bound we must bring the proof to that one contact without paying for a third record. The same change makes every edge necessary.

Start with the letter graph on the path \(P,S,C,T,Q\) from the opening argument. We will specify two ordinary branches of its machine. First arrange the graph so that each of its tests matters.

\textbf{Keeping each edge essential.} Replace the old color test by a bit toggled on each ordinary letter transition and copied on the two return arcs. Neither pin tests the bit. Add a selector for each letter, both initial and final, with a self-loop on all other letters and no transition on its own. Selectors have no toggle. Retain the two escapes and give them and selectors zero reports. The selectors cannot accept a full marked history since the prefix contains all letters. In a static assignment the two pins rule out both escapes at the center. A regular tag would have to toggle around a triangle and return unchanged. A selector fails on its own triangle. These contradictions already hold on the constant alphabet of tags, omitting all machine-state checks.

Delete any triangle arc. Choose its selector at the center. On that triangle fill internal vertices before the cut with plus and those after it with minus. All other triangles copy the selector. Delete an entry or exit edge instead, including an outer pin. Use minus throughout the scan for a broken entry and plus for a broken exit, continuing the escape up to the break. These are static witnesses, so every readout can be assigned its true value. On any subset of edges the readouts still exclude no decoded assignment.

\textbf{One clock.} Use the preceding letter triangles, escapes, selectors, toggle and two branches. Replace the machine history by a fixed string containing every letter, followed by the consecutive integers starting at zero in canonical binary, low bit first, with separators. Valid words stop just after an all-ones integer, of length \(S\) between 1 and \(2^{\lfloor c k\rfloor}\). Write \(m(S)\) for the word length. Then

\[               2^S\le m(S)\le C(S+1)2^S .\]

The separator after the last number is the ordinary separator, so the words are nested. The first branch recognizes precisely the invalid words. Check the prefix, separators, canonical form, length limit, initial zero and final all-ones test by a finite control with a position counter. Guess one adjacent pair and one position for a wrong increment. Scan the first number with carry initially one, save the expected bit, and compare at the same position of the next. Check the length separately: it grows by one exactly at overflow, when the new top bit must be one. Detect overlong fields with a saturating count. This uses \(O(ck+1)\) record bits and polynomial circuits, including a counter for the guessed position. The second branch accepts everything and keeps a saturating record of the greatest completed number length since the prefix, initially zero.

For a small fixed \(\eta>0\), at a high price \(D_t\ge\eta k\) use threshold \(S_t=\lceil D_t/h\rceil\), with \(h\) specified below. The report at the center is one only on the second branch once its maximum is at least \(S_t\). A fixed report through the word of length \(m(S_t)\) rules out every run. Conversely every shorter word has a run with \textbf{all} enabled reports zero. Invalid words use the first branch. A shorter valid prefix never reaches length \(S_t\) and all earlier thresholds are at least that large. The two-record path argument applies to the system with these center states restricted to zero reports: escapes and selectors remain, and every non-pin one-end projection is still unrestricted among the allowed values. Thus its two-record opening cost is at least \(m(S_t)\). We need no triangle shortcut.

\textbf{The graph.} Write \(A\) for the constant number of vertices of this letter graph. Take \(h=\lfloor\gamma\log_2 k\rfloor\) levels, choosing \(\gamma>0\) so small that \(A^h\le k^{1/4}\). Each vertex of a new letter graph is replaced by a disjoint child copy. Choose one contact leaf in each child. Join contacts by exactly the edges of the new graph. Attach each further copy at such a single vertex, so no cycle can cross between copies. Choose a contact not previously used to connect children. In a subtree of \(A^j\) leaves fewer than \(A^j/(A-1)\) leaves have been used, since the joining steps below the top use \(A+A^2+\cdots+A^{j-1}\) contacts. This gives bounded degree.

Each leaf stores one level and one record, interpreted at its unique ancestor of that level. The bottom graphs are at level one. On an edge introduced at level \(i\), if either endpoint level is higher than \(i\), require identical levels and records. If both equal \(i\), apply the letter graph test. Otherwise allow the pair. Read each center report only at its contact (the center itself at level one), with zero for a different level. Give each pair (center, enabled threshold) its own report bit. Different thresholds can ask different questions of the same record. Each answer is a function of that leaf, so every static assignment extends. Control only the outer entry pin of the top graph by the initial threshold.

In an intact child, if one leaf uses an ancestor label, connectivity forces that same value everywhere in the child. Otherwise the child must solve its own contradiction. Induction therefore forces the top letter graph, which is impossible. Conversely a deleted top edge gives the static witness above, constant within each child. If an edge of a child is deleted, solve that child by induction and put only top labels in the other children. Use the top witness for deletion of one edge incident to the broken child, ignoring its value there. Every incident top test now passes because that endpoint uses a lower level. This proves indispensability all the way to individual tests. The same argument for inconsistency needs only level and finite tag, including the toggle, and ignores the number data.

\textbf{Lower bound at high prices.} Fix all enabled reports to zero for the purpose of constructing traces. In the dense product restrict each local center alphabet accordingly. A legal value from that product satisfies the report restriction at the sparse contact whenever it represents this level, and otherwise reports zero there. Hence every trace of the restricted dense product is a sparse trace. For record cap \(2\le s\le h+1\), every traceless sparse schedule under these restrictions has at least

\[                    m(S_t)^{h-s+2}/s\]

bags. Indeed the lower half of the opening recurrence uses only the two-record price and the fact that of three meeting lifetimes at most two have a moment alone. No path or color assumption for three records enters that inequality.

\textbf{Upper bound at high prices.} Run the two-record word at each node, retaining its selected report throughout that call. Insert a singleton at both ends of the walk and between consecutive edge bags at their common vertex. Each vertex lifetime has an instant alone. At one such instant, start at its child contact, walk by edges to the first leaf of the child witness, execute it, then walk back from its last leaf to the contact. Use at most two leaf records. At level one simply run the word. Keep the contact when waiting for or returning from the call.

Why must a trace obey the parent test? From the first entrance to the last exit, adjacent bags overlap. On every internal edge an ancestor value propagates in \textbf{both} directions. If no such value occurs, the local witness is impossible by induction with its report held fixed. Thus each parent lifetime really has one value. A value higher than the parent would propagate through the entire parent walk. At the root that is impossible. Otherwise we have a run on the forbidden word with a fixed report. This proves the induction even when the trace chooses its own report values. There are at most \(h\) live reports. A walk between contacts costs at most \(2A^h\) visits in addition to a child call. With at most \(C m(S_t)\) lifetimes per call, the total is bounded by \(A^h(C' m(S_t))^h\) by summing over the call tree.

\subsection{Hiding a record and then reading its tag}\label{hiding-a-record-and-then-reading-its-tag}

Take the twelve-layer encoding with \(W=(0.49+o(1))k\) primary bits per vertex. Round the layer parameter to a square. Choose \(c\) small enough for the linear data map and the sequential circuit work space. A location is a choice of one failed row per layer. Every assignment has one. Use private gated copies as in the explicit simulation above. Each copy checks an edge on two decoded records. Separate checks of the finite tags and levels from the tests using the rest of the data. All gates have bounded fan-in and guards have constant width.

Distinguish one location per vertex. In the pair of distinguished locations at each edge, use a shared decoder for the tag at each endpoint, guarded by that endpoint\textquotesingle s distinguished activation. The decoded tag is shared only among the incident distinguished pairs. The other copies remain private. We can \textbf{expose} all tags by pinning a constant number of primary bits per vertex. In each layer fix the symbols in one designated row to a pattern failing its equation. This does not restrict the record. The other columns still span the entire data space and their data digits can be set freely. With these pins the tag tables at the designated pairs are directly available, with no need to compute the decoder.

For each threshold use a separate private unary check at every center location, conditional on that location being active and on the corresponding control. It checks equality to the report for this center and threshold. Guard every clause of that check with the negative control literal. Likewise condition the left outer pin on its control, leaving shared decoder definitions conditional only on activation.

In particular the exact solution comparison holds edge by edge. For any permitted decoded assignment, use the pinned row patterns even where optional. Fill in the remaining data to realize each record, set every report to its true value and evaluate every active copy. Conversely each retained edge has at least one active pair, and every active decoder sees the same underlying record. Exposure need not make that pair unique.

Here are the costs and two details of the simulation.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  While visiting an edge, hold both primary blocks and inspect all location pairs and the required unary checks, retaining their control bits. The shared decoder can be evaluated from scratch with its outputs held for the current test. A running sum for each coordinate in turn, with the record and finite scan logic, fits in \(W/100\) more bits by decreasing \(c\). Each visit uses polynomially many bags. A fully read active copy forces the actual decoded relation. Keep the common primary block on moving between edges.
\item
  For the lower bound exclude the distinguished row from the allowed defects, losing only one option per layer. This keeps the shared decoders inactive. Count the private unary gates among the exclusions for a changing defect, just as for private edge gates. The growing-budget transfer therefore lifts neutral traces up to the moment that exposure is affordable. At that point we use a different lower bound.
\end{enumerate}

\subsection{Pricing one indispensable test}\label{pricing-one-indispensable-test}

First convert the bounded-width tests to ternary clauses by the private parity squares above. Keep each square with its test. Postpone the occurrence reduction. A control is a bit \(\lambda_i\) with availability threshold \(i\). Use \(\lambda_k\) for the left pin. A control can have several uses. Set \(D_{K+1}=0\). A high price \(D_i\ge\eta k\), for a small fixed \(\eta>0\), enables the report at length \(S_i\). Each lower price including zero enables the fixed row patterns exposing the tags. Make the pattern pins implications from that control. All control uses here are negative literals, including in the parity squares.

For the lower prices we will vary the representation of one indispensable edge. Choose one bottom triangle edge \(e\), keeping the shared decoders separate from its private tests. Take a connected graph of cubic expanders in a chain joined by single bridges at distinct vertices. Use sizes \(\Theta(2^j)\) for \(0\le j\le J\) with \(2^J\ge\eta k\) minimal. Give one non-bridge vertex of the first block odd charge and the others even. For each vertex and each violating pattern of its incident edge bits let \(E\) be the clause excluding that pattern. \textbf{Do not assert these clauses.} For each ternary or shorter clause \(H\) in the test of \(e\) use instead

\[                    H\vee E\qquad\text{for every }E .\]

Use common graph bits and private ternary disjunction chains. This is the same test for \textbf{every} assignment of graph bits, since at least one \(E\) fails. Thus these bits can be restricted without affecting even a partially deleted system.

At a positive lower price \(D_i\) force all graph bits outside the first \(1+\lceil\log_2 D_i\rceil\) blocks to zero, including the outgoing bridge. At zero force all bits to zero. These are again implications from \(\lambda_i\). The strongest available prefix restriction leaves \(O(D_i)\) free edges for the smallest available positive price. The whole graph has at most \(k/1000\) edges by choosing \(\eta\) sufficiently small. Omit this graph altogether for a list containing only high prices and zero.

Here are both directions of the cost calculation with the controls set according to the budget.

\begin{itemize}
\tightlist
\item
  To recover \(H\), branch on the free graph bits. At each leaf some \(E\) fails. Resolve along its private chain to recover \(H\vee E\) and remove fixed literals with the pin units. Resolve up the tree, carrying subclauses as usual. At zero use just the odd vertex, whose three incident bits are zero. This costs polynomial overhead times \(2^{O(D_i)}\) at positive lower prices and uses only the free graph names plus constant temporary space beyond the proof being simulated. At high prices the same cost is \(2^{O(k)}\).
\item
  For the converse at a positive lower price, use a satisfying assignment after deleting \(e\), including all exposed rows and all enabled readouts. Leave the internal edges of the last free block unset. Set the bridges through it to one on the path from the first block, all later bridges and blocks to zero. In each earlier block the residual charge is even. Routing the paired odd vertices along paths satisfies it. The last free block has odd residual charge, also when it is first. A clause before splitting is now true or projects to a local Tseitin exclusion on that block: if \(H\) is true the disjunction is already true, and if false only the parity condition can remain. The expander bound forces \(2^{\Omega(D_i)}\) steps for growing \(D_i\).
\item
  At a high price set all graph bits to zero. The clauses project to truth or the original \(H\). No extra variable space is needed for the projection.
\end{itemize}

For clarity, any private disjunction chain reduced to at most three surviving literal positions projects without a proof-length penalty. Use links \(\neg u_{j-1}\vee L_j\vee u_j\) with endpoints \(u_0=1,u_m=0\), one literal per link. For a true constant literal put the cut there, with preceding wires one and later wires zero. Otherwise put the middle surviving literal at the cut. Pass the negation of the first surviving literal forwards to the cut and the last literal backwards to it. Use one before the first and zero after the last. This leaves the three-literal clause at the cut and tautologies elsewhere. With two use the first as the cut and pass the second backwards. With one or zero use a cut at the surviving literal or anywhere, respectively, putting one before and zero afterwards. The subclause projection thus applies to arbitrary mixed proofs. For upper bounds resolving all links recovers the full disjunction in constant time here.

\subsection{Exact prices for the controls}\label{exact-prices-for-the-controls}

We give details because an additive error of one would miss the point. For each threshold used, compute \(q_i\) by the Horn tracks \(P_{i-1}\) without the final denial, taking the last updated variable as output. Use the single interface clause \(\neg q_i\vee\lambda_i\). In the rest of the core split variables with many occurrences into directed occurrence cycles first, including the occurrences of \(\lambda_i\) but excluding \(q_i\). Keep the interface as one of these occurrences. Thus \(q_i\) has one use outside its tracks. All remaining core variables have bounded degree. Remove tautologies and duplicate literals first.

Apply the two-switch construction of the threshold theorem with the following details.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Guard every track source by \(a\). For each core clause, including each interface and cycle link, use three private choices with switches \((a,b,a)\). Put the output literal \(\neg q_i\) in the \textbf{middle} position of its interface and repeat \(\lambda_i\) in the outer positions. Elsewhere pad a short clause by repetition.
\item
  The switched sources, updates, choice disjunctions and guarded implications are the main clauses. Add a test implying the negation of every literal of its own main clause and the two disjunction chains forcing \(a,b\) unless a test is true. Use the positive-first occurrence paths and paired order of the earlier switch construction. There is no random-access requirement here, so use plain paths. Only \(a,b\) have unbounded degree here.
\item
  Minimality uses the same deletion witnesses. In particular, when \(a=0\) either constant assignment on an individual track bank is possible, so its output can take either value when testing a middle implication with \(b=1\). When \(a=1,b=0\) all tracks may be one and only ordinary literals are tested under \(a\). The other core clauses always have a free choice. For a track test use both switches off for an update, and \(b=0\) for a source. Breaking one chain permits its switch off. Every main occurrence is paired with its opposite test occurrence, so the path deletion witnesses apply too. This proves minimality, width three and at most three occurrences.
\end{enumerate}

At cap \(t\), project the proof to the core by the step projection. Identify copies, set switches and chains true, tests false, choices equal to their guarded literals. Give all available banks constant one. For \(i>t\) the track lemma gives a trace with output false on \textbf{every} visible lifetime, using the projected bags after all steps. Thus setting \(\lambda_i\) to the availability bit of \(i\) satisfies every interface. This is a time-dependent substitution, constant on intersections. A mixed proof can project to a shorter proof but cannot evade the resulting lower bound. If \(t<k\) the left pin is missing and the projected system is satisfiable.

At a positive lower price use the expander projection above. At every price minimality alone charges at least \(M\) downloads. For a high price set the graph bits to zero. We give the precise record bound below. Every projection here uses the budget of the \textbf{entire proof}.

At cap \(t\) first compute the highest needed output, then the others in decreasing order. Only the left pin and the selected price control are needed. If these coincide, use just one. At each bank \(i\) there are at most \(t-i\) saved units. Recompute \(a\) in constant space besides those units \textbf{before} the sweep. Consume it during source initialization and run the \(i-1\) tracks with one temporary slot, exactly as in the sweep lemma. Save just \(q_i\). After all sweeps, derive both switches and the required interface units. Their occurrences are accessible by implication walks. We never try to hold the switches through a full track sweep.

\textbf{Charge the bits.} Use the same simulator, distinguished locations, private readout checks and track controls. Choose \(W=(0.49+o(1))k\) as before and then \(c\) sufficiently small. In the lower bound restore even all \(K-k+2\) controls before projecting the parity squares. Take

\[  s=\max\{2,\lceil(t+K-k+2)/(0.70W)\rceil\}\le h/2 .\]

The growing-budget lifting argument applies since the number of held gates is \(O(hk)\) and the distinguished locations can still be avoided. Repeated visits to a contact impose no extra consistency in this lift: all enabled report bits stay zero. In the upper bound only the selected control, the initial control and \(O(h)\) reports are needed. Inspect each required readout with its center present. The two-block simulation at \(2.01W+O(h)\) still fits below \(k\), including an extra \(k/1000\) names for the price graph and constant overhead. The logarithm of time is between

\[ (h-s+2)S_t-\log_2 s
 \quad\text{and}\quad
 h S_t+O(h\log(S_t+2)+k).\]

Here the upper simulation pays the exponential in \(k\) per leaf visit, only once outside the product. These bounds give both claimed estimates.

\textbf{The linear endpoint.} At zero at most two outputs are needed. The zero control itself exposes the rows. Write \(p=A^h\operatorname{poly}(h)=o(k)\) for an upper bound on the number of relevant ternary clauses before occurrence splitting. Take the interface and pin clauses for the at most two outputs, the designated tag tables under the one chosen row pattern at every vertex, and their private parity squares. For the priced edge use only the odd vertex, its zero pattern and the constantly many required bit pins when a price graph is used. Include the selected chain links. Each vertex has bounded degree. Each test, each square and each chain here has constant size per gate. The guarded tag tables can be derived from these clauses in \(O(p+1)\) steps. For a square first recover its clause by constant-size branching on its support and private bits, using subclauses. Then use the known pattern to remove the guards.

There is no factor \(M\) per use. Retain the resulting small set on its occurrence representatives. To recover it, sweep \(a,b\) once more along their paths, ordering the core implications by clause on both paths. Advance a switch to the next needed occurrence in that order. All other outer paths for these implications have bounded length. This retrieves the indicated ternary clauses on their preliminary cycle copies in \(O(M)\) steps. Place the preliminary cycle links after the required non-link clauses on both paths, ordered by cycle and then by gap between successive needed copies. As each link arrives, extend the current implication and erase its predecessor. One pass around each cycle leaves only the shortened links. From a chosen representative propagate implications in each direction along this shortened cycle to relate every needed copy to the representative. The two directions use the forward path from the representative and the forward path to it. Move every selected literal once using these implications. This costs \(O(M)\) steps, keeping only \(O(p+1)\) names and constantly many temporary names. The small set fits with room to spare. The track and switch sweeps also cost \(O(M)\). The tag proof finishes the linear bound.

\textbf{Exposure and small prices.} Use the same price graph on one fixed bottom edge, with the same deletion witness argument. At exposure the tag now includes the level. Decode a fixed block of \(O(\log(h+1))\) bits onto the level and finite tag and use separate bits for the remaining data. The tag tests need bounded fan-in circuits of size polynomial in \(h\) instead of single constant tables. Guard their gate clauses as before. Share the decoded tag outputs at distinguished pairs. In the lower lift these pairs are inactive. In the upper simulation all tag work takes \(o(k)\) additional bits.

At zero we must still pay linear time, even for the enlarged tables. The exposed tag system has at most \(A^h\operatorname{poly}(h)=o(k)\) names and clauses including the local gates. Obtain it by the ordered sweeps and shortened cycles above, keeping all required names. Make one bag for each letter graph, containing its \(A\) tags. When attaching a child decomposition, link to \textbf{any} bag of the child containing the contact. The bags form a tree and the bags of each tag are connected, even when the contact is deep inside a child. Each bag carries \(O(\log(h+1))\) bits. For each forbidden tag pair recover its exclusion by evaluating the local gates under that assignment, resolving the assumed bits into the derived clause. Equivalently propagate each gate literal with the negations of the assigned bits attached, keeping subclauses. This costs polynomially many steps in \(h\). At a leaf bag eliminate the bits not shared with its neighbor by all resolvents, passing clauses on the intersection. At most \(3^{O(\log(h+1))}\) clauses occur locally. The root yields the empty clause by tag inconsistency. Total work after loading is \(A^h\operatorname{poly}(h)=o(k)\). At positive small prices the same calculation uses the earlier prefix branching bound. The threshold, minimality and occurrence arguments are unchanged.

\textbf{Limits.} The graph above is fixed for a given \(k\), even if one changes every price. The lower bound uses its record semantics. The expanded Boolean formula need not have a tree of small bags. The theorem does not fix individual step counts or prescribe the cost of a proof measured by the number of different clauses.

\subsection{How much extra space must end the delay?}\label{how-much-extra-space-must-end-the-delay}

Can a short proof need a whole stack of separators even when a much narrower refutation exists?

\textbf{Treewidth bound.} For all large \(k\) there are explicit minimally unsatisfiable 3-CNFs with at most three occurrences per variable, \(n=k^{O(1)}\) variables, minimum variable space exactly \(k\) and primal treewidth \(\Theta(k)\) such that

\[\begin{aligned}
 T_t &= 2^{2^{\Theta(k)}} && (k\le t\le c k\log k),\\
 T_t &= 2^{\Theta(k)} && (t\ge C k\log k).
\end{aligned}\]

The first lower bound counts downloads even against semantic inferences. The second concerns ordinary resolution. The constants \(0<c<C\) need not coincide. We do not locate the exact breakpoint. The primal graph joins names appearing together in a clause.

\textbf{Why the range is sharp.} For any unsatisfiable CNF of primal treewidth \(w\) on \(n\) variables, one can refute in \(n2^{O(w+1)}\) steps with \(O((w+1)\log(2n))\) live names. Contract neighboring bags when one contains the other. Root the decomposition. Every nonroot bag introduces a new name, so at most \(n+1\) bags remain. Assign each clause to a bag containing it, which exists by the subtree intersection property for cliques. Process children in decreasing subtree size and accumulate their clauses on the parent bag. After adding its assigned clauses, eliminate all names outside the intersection with its parent by resolution, passing only surviving clauses. At the root eliminate everything. This computes projection by the trace lemma. Ignore duplicate clauses. Each bag and transfer uses \(2^{O(w+1)}\) steps. Descend to the largest child first, before loading local clauses. An ancestor with pending clauses occupies at most one bag and the current descent from it is through a child with at most half as many nodes. This accounts for the logarithm.

\textbf{Lower example.} Use the single-contact product without reports or exposure. Take the one-word error automaton with \(S=2^{\lfloor c_0 k\rfloor}\) count bits for a sufficiently small constant \(c_0\). Prefix by all letters and keep the toggles, selectors and escapes. There is no second accepting branch. The two-record traversal still works, deleting any edge still restores satisfiability and the dense-product lower bound uses the length of the one counting word at every level. Use \(h=\lfloor\gamma\log_2 k\rfloor\) as above.

Encode with \(W=(0.49+o(1))k\), using private location circuits. Price one bottom edge by an odd-charge cubic expander on \(\Theta(k)\) vertices with fewer than \(k/1000\) edges. Use the earlier disjunction construction, with no pins on graph bits. Control only the outer entry by a single threshold \(k\), using the paired paths of the sweep lemma. Polynomial access time now suffices. The two-record upper proof fits with over 100 spare places before the threshold, including the expander branching. Hence the minimum is \(k\). At cap \(t\le c k\log k\) project away the threshold and restrict graph bits to zero. The product lower bound applies at \(s=\max(2,\lceil t/(0.70W)\rceil)\le h/2\). Restoring the single entry control through the parity checks costs one place. We still have \(t+1<0.70(s+1)W\) for large \(W\). For the matching double exponential upper use the traversal at \(k\). For unrestricted resolution project away the threshold and instead satisfy the network minus the priced edge. The surviving clauses project to the expander contradiction, costing \(2^{\Omega(k)}\) even without the cap.

\textbf{Why the printed formula has small treewidth.} Start with the tree of letter bags. Keep the primary blocks for the constantly many leaves in each bag. Put the expander bits everywhere. Attach each location circuit at the bag for its edge, in a path of its evaluation frontiers. Keep a gate from definition through last use, using separate gates for recomputations. The circuit space bound gives \(O(k)\) names per bag. Each parity square or private disjunction chain attaches locally with constantly many further names.

Two layout choices matter.

\begin{itemize}
\tightlist
\item
  Refine the tree to bounded degree by copies of bags, with one leaf per clause. First split high occurrences of each name into a cycle of implications in depth-first order. Route each implication along the tree path between its consecutive occurrences by carrying the first copy to the bag of the second. Each tree edge is crossed at most twice per name, including the return. Every crossed bag contained that name to begin with. Thus the width stays \(O(k)\). Identifying copies projects schedules back without cost. Walking a cycle to substitute a representative in an axiom costs constant extra space and polynomial time.
\item
  Attach the track updates as a path retaining their current values, together with the switches and output as needed. After adding the three-way choices and tests, order the main clauses by a depth-first traversal of this enlarged tree. Arrange both test chains and each high-degree paired path in this same order (reverse the positive side towards the center). Interleave the two switches in traversal order, retaining one current implication for each switch during the sweep. Put the central switch and output occurrences everywhere if needed. The same crossing argument adds constantly many names per edge for these global paths. Other names have bounded degree and their split copies can replace the original in all its bags. Choose the track region first in the traversal, respecting its update order. This retains the paired sweep and uses no random-access trees.
\end{itemize}

The threshold proof still gives minimality, three occurrences and width three. The decomposition gives treewidth \(O(k)\). The matching lower bound follows by applying the general upper estimate to the double-exponential interval. A width \(w=o(k)\) along a subsequence would give a singly exponential proof inside that interval. Thus a wider delay requires changing the graph of the \textbf{printed formula}. The treewidth bound here concerns this plateau example, not all the programmable lists.

\textbf{A decision consequence.} Even if supplied with a decomposition of width \(O(k)\), distinguishing \(V=k\) from \(V>c k\log k\) is EXPSPACE-hard for these sparse minimally unsatisfiable inputs. Here the promise concerns the supplied width \textbf{upper} bound. Use the accepting-history test of the growing-budget reduction instead of the counter in every copy, with its fixed prefix, selectors and toggle. Take \(k\) a sufficiently large polynomial of the input length. The error test ignores the prefix after checking it. If the machine accepts, the two-record walk on that history works at every level. If it rejects, every word admits a run. The two-record price is then infinite. The same nested interval bound excludes \textbf{every finite} schedule at the smaller record caps, by applying it with arbitrarily large finite lower bounds. The tag contradiction, deletion witnesses and decomposition use neither acceptance nor a stopping time. The decomposition can be listed during construction. This restricts the earlier space gap to one indispensable network with a supplied narrow decomposition.

\section{Can we recognize a fast proof if we already have one?}\label{sec:12}

Give the algorithm the exact minimum memory \(k\), a budget \(K\ge k\) and an actual linear proof at \(K+1\). Ask whether it can save the last variable and still meet a deadline \(L\).

\begin{statementblock}{Theorem}{deadline}{Recognizing a fast proof}

The inputs are minimally unsatisfiable 3-CNFs of \(M\) clauses with at most three occurrences per name. Supply also a path decomposition of the primal graph of width \(O(K)\). Distinguish

\[   T_k\le L \qquad\text{from}\quad s_K>L .\]

An early finish must be possible in ordinary resolution at the minimum. A late finish persists even for semantic proofs counted only by downloads, at the higher budget. Completeness means a separator in the stated class and hardness by polynomial many-one reductions with promised outputs.

\begin{itemize}
\tightlist
\item
  With \(L\) in unary this is NP-complete, even for \(k=\Theta(\log M)\).
\item
  With \(L\) in binary it is NEXP-complete. Restricting to \(k=\Theta(\log M)\) gives PSPACE-completeness.
\item
  With \(L=2^e\) and \(e\) in binary it is EXPSPACE-complete. At \(k=\Theta(\log M)\) this again gives PSPACE-completeness.
\end{itemize}

In all rows we can require \(K=\lfloor Bk\rfloor\) for \textbf{any fixed rational} \(B\ge1\), including equality. Except in the unary row we can instead take \(K=\lfloor c k\lfloor\log_2 k\rfloor\rfloor\) for a small absolute rational \(c>0\). In each logarithmic-memory hardness result, for \textbf{any} fixed positive integer \(d\) we can require the late case to have \(s_K>2^{M^d}\). The constants in the logarithmic restriction and the reduction can depend on \(d\). In the two unrestricted large-deadline reductions the late case has \(s_K>2^{2^{\epsilon k}}\) for an absolute \(\epsilon>0\). All these prices are finite.

\end{statementblock}

\textbf{Why the encodings matter.} Guess a resolution proof at \(k\). Unary and binary allow polynomial and exponential time respectively. For a binary exponent, keep a bit per possible clause and a step counter as in the hidden profile proof. Exponential space suffices. At logarithmic \(k\), record just the current names and the subset of clauses on them. There are at most \(4^k\) such clauses. This board has polynomial bit length, so a shortest computation takes at most exponentially many steps. Cap the counter there, comparing exponents first. Deterministic simulation of nondeterministic polynomial space gives the last upper bound. A separator need not verify the promises.

\textbf{Two ways to stop.} Use a complete language for the desired class and a fixed machine for it. Write \(n\) for its input length. We need an automaton whose shortest rejected word is short on acceptance and very long, but finite, on rejection. Allow two formats with distinct headers after the fixed prefix containing all letters.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  A valid accepting history with fields of \(2^r\) tape cells. Even for a nondeterministic machine the error check works. Mark each nonfinal head with the chosen legal instruction. Check at that head that the instruction is allowed. Check each successor cell from its old neighborhood, ignoring the next instruction annotation. The unique head now binds the choices for \textbf{all} cells of the next row. Without this annotation, different cells might use incompatible moves.
\item
  The complete count on \(2^r\) bits from the two-record construction.
\end{enumerate}

Accept errors, including format errors. The second option ensures a rejected word of finite length. If the machine rejects, the shortest rejected word has length \(m\ge 2^{2^r}\). The initial input can be much longer than \(r\). Compare the cell index successively with each of the \(n\) hardwired positions and accumulate the expected symbol, returning blank elsewhere. This costs \(O(nr)\) gates but only \(O(r)\) live bits. The rest of the test is unchanged.

\textbf{Transferring the gap.} Use this same automaton at every level of the single-contact product without reports, exposure or price graph. Set \(W=\Theta(r)\) as in the sparse transfer and take \(k=\lceil W/0.49\rceil\). Choose a sufficiently large constant height \(h\) for fixed \(B\), or \(h=\lfloor\gamma\log_2 k\rfloor\) for the growing ratio. In both cases ensure

\[  s=\max(2,\lceil K/(0.70W)\rceil)\le h/2 .\]

The only controls are entry at \(k\) and an escape at \(K+1\). Implement the latter by adding the two core clauses \(\neg\lambda_{K+1}\vee z\) and \(\neg\lambda_{K+1}\vee\neg z\) on a fresh \(z\). Use the exact control construction. Below \(k\) the entry pin is absent, so a static witness exists. Through \(K\) the extra clauses project to true. At \(K+1\) sweep only that bank, recover its interface and the two clauses by a constant number of linear walks and resolve. This linear proof is printed without knowing the answer. Minimality uses the main-clause tests, irrespective of which way the core fails.

\textbf{Why the lower bound counts downloads.} Start with the actual bags of any schedule at cap \(K\). Project each bag separately, keeping its position. Set both switches and their chains true, all tests false and the entry tracks true. Use the track trace for the unavailable escape, with its output false whenever visible. Set the interface bits to their availability values. Each remaining choice or copy projects to a constant or a single underlying name. Thus a trace of the projected schedule lifts on the same bags, including their consecutive intersections. Restoring both control bits for the parity checks fits since \(K+2<0.70(s+1)W\). No extra bag is needed. A trace for the denser product also works at each single contact. Thus the sparse simulation and the lower half of the opening recurrence charge at least \(m^{h-s+2}/s\) bags, where \(m\) is the shortest rejected word length. Each level costs at least \(m\) at two records, and only \(s-2\) levels can escape that charge.

The two-record walk costs at most \(A^h(Cm)^h\) visits, with \(A,C\) absolute. Its simulation fits in \(2.01W+O(h+1)<k\) places, including the switches for large \(r\). The opening bound gives

\[   m^{h-s+2}/s \le s_K\le T_k
         \le (Cm)^h 2^{O(k)} \operatorname{poly}(n,r).\]

Here \(A^h\) is polynomial in \(r\). The number of gates may now depend on \(n\), but the forbidden-pair count charges only \textbf{held} gates. Thus \(V=k\) in both outcomes.

Use the preceding tree layout, traversing the constant-branching product in depth-first order. Keep each ancestor\textquotesingle s letter bag during descent. At one time at most \(h\) such bags and one local evaluation are live. Place the two track paths first, in series, retaining their outputs, and carry the two switches as before. The same ordering of occurrences works on this path. An original name is carried throughout its interval, so the two possible crossings per cut of its occurrence cycle add only a constant factor. Width is \(O(hW+K)\), hence \(O(K)\). The circuit for the initial row uses one comparison per input position. Print all these gates, releasing each at its last use. Thus \(n\le M\le
\operatorname{poly}(n,r)\), with fixed polynomial degrees independent of the multiplier in \(r\).

\textbf{Setting the deadlines.} Use sufficiently large inputs, padding the finitely many smaller ones if necessary.

\begin{itemize}
\tightlist
\item
  For NP and PSPACE set \(r=\lceil a\log_2 n\rceil\) with \(a\) a sufficiently large integer. In NP a successful history has polynomial length. Since \(h\) is constant, the upper bound is polynomial, so print a larger fixed polynomial deadline in unary. In PSPACE a halting deterministic decider using \(n^p\) cells takes \(2^{O(n^p)}\) steps by counting configurations. Use \(L=2^{n^{p+1}}\) in either encoding. The padded row length contributes only \(O(r)\) to the log of a history length. Taking \(a\) large gives \(2^r>M^d+\log_2 s\) and puts the late price above either deadline. Indeed substituting \(a\log_2 n\) into the size polynomial leaves its degree in \(n\) bounded independently of \(a\).
\item
  For NEXP and EXPSPACE let \(2^{p(n)}\) bound respectively time and space. Take \(r=4p(n)\) with \(p(n)\ge n\). For NEXP an accepting history has length \(2^{O(r)}\), so take \(L=2^{r^2}\). For EXPSPACE the configuration bound gives a history of length at most \(2^{O(2^{p(n)})}\) on acceptance. Use \(e=2^{r/2}\). Both deadlines have polynomial encodings, absorb the product cost and lie below the late bound. Since \(k=\Theta(r)\), the late lower bound has the asserted double exponential form.
\end{itemize}

\href{https://arxiv.org/pdf/1904.02991\#page=2}{Atserias and Muller} separate short from long \textbf{unrestricted} resolution proofs. Here all instances come with a short proof. The hard question is whether one can retain speed after reducing its memory budget.

\subsection{Can the wiring itself give away the answer?}\label{can-the-wiring-itself-give-away-the-answer}

\textbf{Fixed incidence.} In every deadline reduction, fix the input length before seeing the input. We can fix every unsigned clause, the decomposition, both budgets and the deadline. Only literal signs need vary. Even the width-three, three-occurrence and minimality promises survive. For the NEXP and EXPSPACE reductions at most twelve signs change per input bit.

Why is this delicate? To force an input wire \(Y\) to a bit \(x\), try two arms, one for each value \(j\). Put \(L_1=Y,L_0=\neg Y\). One arm should transmit a demand from switch \(a\) to switch \(b\) and force \(L_j\) when \(x=j\). In the other arm the connection should disappear. But deleting a useless connection cannot make a contradiction satisfiable. We let each connection do a second job, certifying a local test even when the arm is off.

\textbf{Four ports.} In each arm use six private bits \(u,v,c,d,e,f\). Add the main clauses

\[             a\to\neg u,\quad b\to(c\vee L_j).\]

Use the usual test for each, with two changes. The test of the first demands \(v\) in place of \(u\). The test of the second demands \(d\) in place of \(\neg c\). Thus the first main clause and its test would together demand the first pair of ports \((\neg u,v)\). The second would demand \((c,d)\).

In an off arm add the following six clauses directly, without tests. In an on arm exchange \(c,d\) and simultaneously \(e,f\), reordering the clauses back onto their original supports.

\[\begin{array}{lll}
 u\vee e\vee f, & \neg v\vee\neg e, & v\vee f,\\
 c\vee d, & \neg c\vee e, & \neg d\vee\neg f .
\end{array}\]

Count the ports too. Each bit occurs at most three times. If \(c\) holds then \(e,\neg v,f,\neg d\) follow and \(u\) is free. If \(d\) holds then \(\neg f,v,\neg e,u,\neg c\) follow. Hence each port alone is possible but neither pair together is. The demands \(\neg u,c\) coexist precisely in the off arm. With both switches on this forces the correct input value.

\textbf{Deletion check.} For the six internal clauses in row order, the following assignments in order \(uvcdef\) satisfy all the other internal clauses and allow one of the two forbidden pairs:

\[  010100,\quad010110,\quad001110,\quad
  010001,\quad011001,\quad001111 .\]

Swap the same bits in an on arm. Enable only the corresponding test. For the first pair take \(a=1,b=0\). For the second take \(a=0,b=1\) and make \(L_j\) false. All other arms need at most one port. The rest of the formula has a free switch.

For deletion of a main clause or test implication in an arm, enable its test and turn the other switch off. If the main clause is missing demand only the test port. If the port implication is missing demand only the main port. For a spared switch or data literal make just that literal true and use only the test port. These witnesses also justify splitting occurrences as before. For all earlier deletion witnesses at least one switch is off, so every data wire is free. Use one preliminary cycle port of \(Y\) per arm, shared by its main clause and test. Apply the bounded positive-first split there. Leave the six private bits unsplit. The bounded local refutation of each test still costs constant time and space, so the paired sweeps and linear endpoint survive.

\textbf{Cost and layout.} Replace hardwired bits by these wires, using private input gates within each guarded circuit and never simplifying according to their values. In a lower-bound trace fix all such wires and their copies to the input, and keep consistent arm values throughout. In the upper proof derive a requested bit from the two switches by the constant-size local implication and a cycle walk. This costs polynomial time and constant extra space per use. For \(n\le r\) keep one wire per input bit across the layout before occurrence splitting, adding \(O(r)\) width. Each of its two arms changes six signs. For longer inputs give each comparison its own local copy of the arms, so no long input vector must be held. Every occurrence order is fixed in advance. This proves hardness under a common incidence pattern, without a lower bound against nonuniform advice.

\section{What can we learn from a noisy time curve?}\label{sec:13}

A drop can carry a bit even when we know both its heights. Put it in the first or second half of an interval. Reading the midpoint tells us which half to search next. How many bits could we recover?

Fix the horizon \(k,\ldots,K\) of the prescribed times theorem, with \(b=K-k+1\) positions. A sender encodes a binary message by a formula of minimum space \(k\) with at most \(k^d\) names for a fixed sufficiently large \(d\). A receiver knows the code and parameters but sees only answers to \(m\) queries, \(1\le m\le b\). A query at \(t\) returns \(H_t=\log_2\log_2 T_t\) with arbitrary additive error at most \(E\). Require exact recovery of every message for every allowed sequence of errors. Capacity is the largest number of whole bits one can send. Logs below are binary. We make no assumption that measuring a height is efficient.

\begin{statementblock}{Theorem}{capacity}{Information in noisy observations}

Let \(1\le E\le c'k\) be an integer for a sufficiently small absolute \(c'\) and put \(q=\lfloor k/E\rfloor\). For any \(m\) distinct fixed positions and for deterministic adaptive queries the respective capacities are

\[ \Theta\left(\log\binom{m+q}{q}\right),\qquad
 \Theta\left(\min\left\{\log\binom{b+q}{q},
                  m\log(2+q/m)\right\}\right).\]

The lower bounds hold for minimally unsatisfiable formulas of width and occurrence at most three with a linear proof at \(K+1\). The upper bounds allow arbitrary clause widths.

\end{statementblock}

For example, take constant error, \(b=\Theta(k\log k)\) and \(m=\Theta(k\log\log k)\). A fixed list gives only \(\Theta(k\log\log\log k)\) bits. Choosing each query after seeing the previous answers gives \(\Theta(k\log\log k)\) bits.

\subsection{From formulas to ordered lists and back}\label{from-formulas-to-ordered-lists-and-back}

Let the adversary round each height to a nearest multiple of \(2E\), breaking ties consistently. The state count above puts every height between zero and \(k+o(1)\). We get a nonincreasing list over \(P=O(q)\) symbols. On any \(m\) fixed positions its entries are determined by their multiplicities. This gives at most \(\binom{m+P-1}{P-1}\) possible answers. Even adaptive queries cannot distinguish two messages with the same full list.

For the converse take \(r,h,W\) from the prescribed times proof. Use the exponents

\[ e_j=\lceil r/4\rceil+j(2E+4)\le\lfloor r/2\rfloor,\quad j\ge0.\]

Their number \(Q\) is \(\Theta(q)\) and at least two by our choice of \(c'\). We realize \textbf{every} nonincreasing list of \(b\) indices. At each \(t\) open one alternative for its index \(j\), with the counting word on \(2^{e_j}\) bits at every level. Open opposite units at \(K+1\). We use the construction directly, since the constants in a constant-factor estimate need not resolve adjacent symbols.

Every earlier alternative has exponent at least \(e_j\). As \(s=\max(2,\lceil t/(0.70W)\rceil)\le h/2\), the same product lower bound and two-record upper bound give, uniformly,

\[ (h/2)2^{e_j}-O(\log h)\le\log T_t
 \le h2^{e_j}+O(hr+k+\log M).\]

Thus \(H_t-e_j-\log h\) lies between \(-1-o(1)\) and \(o(1)\). Even after enlarging each interval by \(E\) on both sides the intervals are disjoint.

Extend a list on the queried positions by repeating entries. Ranking all lists by their multiplicities gives the fixed-query lower bound. Changing the number of nonzero symbols by a constant factor changes the logarithm of the count by at most a constant factor. Indeed split the nonzero symbols into a bounded number of groups and give each group a filler symbol for unused positions. Multiplicities in the groups recover the whole list. Counting completions of each prefix by the same binomial formula gives polynomial-time unranking.

\subsection{The cost of choosing where to look}\label{the-cost-of-choosing-where-to-look}

A naive count gives \(P\) choices at every adaptive query. It ignores how often the receiver can encounter a genuinely new height. Pad shorter strategies to \(m\) queries. Mark the first occurrence of each distinct rounded value in a transcript. Suppose there are \(u\) marks. Store their query numbers, the sorted set of marked values, and one more object, a binary search tree.

Insert just the marked positions, in time order, into this tree. Its shape has at most \(4^u\) possibilities by the Catalan count. Its values in symmetric order are known because they decrease strictly from left to right. The decoder simulates the receiver. At a marked query it compares the position with those at the already inserted nodes. The first unvisited node on this path identifies the new value. At an unmarked query the answer must equal that of a nearest marked neighbor on one of the two sides. Indeed a previously seen equal value forces equality all the way to that neighbor. One bit suffices, including at the boundary or at a repeated position.

Summing the resulting transcript bound gives

\[ \sum_u\binom{m}{u}\binom{P}{u}4^u2^{m-u}
 \le 2^{m+\min(m,P)}\binom{m+P}{P}.\]

Taking logs gives \(O(m\log(2+q/m))\). For \(q=o(m)\) the logarithm is at most \(m+o(m)\), since \(P\log(1+m/P)=o(m)\).

For \(m\le q\) fixed queries already suffice up to constants. Otherwise partition the first \(p\lfloor b/p\rfloor\) positions into \(p=\min(Q-1,\lfloor q/2\rfloor)\) consecutive equal windows. In window \(i=1,\ldots,p\) start with symbol \(p-i+1\) and drop to \(p-i\). Choose how many entries precede the drop, allowing none or all. Fill any tail with zeros. Choices in different windows never violate monotonicity. Each window supports \(\lfloor\log(1+\lfloor b/p\rfloor)\rfloor\) bits by restricting to a power of two choices and using binary search. We can use fewer bits for a shorter search. This yields

\[ \min\{m,p\lfloor\log(1+\lfloor b/p\rfloor)\rfloor\}\]

bits. Since \(p=\Theta(q)\) and \(b\ge m>q\), this matches the upper bound up to constants. In particular for \(q=o(m)\) and \(m=o(q\log(b/q))\) the adaptive capacity is \((1+o(1))m\).

\subsection{How many rounds of feedback are worth buying?}\label{how-many-rounds-of-feedback-are-worth-buying}

A false early answer can hide the right interval for the rest of a binary search. Asking every question in advance seems safer. In fact the fixed strategy loses more.

In addition to bounded errors, allow up to \(e\) arbitrary replacements, \(0\le e\le m/100\). The receiver chooses up to \(s\) successive batches, \(1\le s\le m\), totaling at most \(m\) queries. Within a batch it must announce all positions before seeing any answers. Positions may repeat. The adversary sees the queries and may concentrate all replacements in one batch.

\textbf{Feedback theorem.} The maximum number of recoverable bits has order \(m\log(1+q/m)\) for \(m\le q\). For \(m\ge q\) it has order

\[ \min\left\{q\log(1+b/q),\
             sq\log\left(1+\frac{m}{sq+e}\right)\right\}.\]

All constants are absolute. In the example above, allowing one fabrication in a hundred leaves the fully adaptive order unchanged. Even reading every position on a fixed schedule now conveys only \(\Theta(k)\) bits if the adversary can replace one percent of them. For both query counts, with one percent replacements, the capacity grows as \(\Theta(\min\{sk,k\log\log k\})\).

\textbf{What one batch reveals.} Round the heights as before. Sort a batch of \(n>0\) positions with multiplicities. Its answer is specified by \(P-1\) ordered cuts, one per symbol threshold. Without replacements this costs \(O(q\log(2+n/q))\) bits by counting multiplicities. For \(e>0\) round each cut down to a multiple of \(\max(1,\lfloor en/(mP)\rfloor)\). At most \(en/m\) answers change, by summing the cut displacements. This is a legal adversary across the whole run. There are \(O(Pm/e)\) grid points, so the new cost is \(O(q\log(2+m/e))\) bits.

Even with variable batch sizes, the number of leaves is at most the maximum product of the branching bounds along a path. At each node take the child with most leaves. For \(sq\le m\) sum the first cost by concavity over \(s\) batches, padding by empty batches. This gives \(O(sq\log(2+m/(sq)))\). Taking the better of this and the rounded bound gives the asserted second term up to constants. For \(sq>m\) that term is of order \(m\), already an upper bound when \(m\ge q\) by the adaptive transcript argument. The full list and small \(m\) bounds also follow from the earlier theorem.

\textbf{Protecting symbols.} We can encode \(\Omega(pa)\) bits in \(p\) symbols of \(a\) bits each and correct arbitrary changes in up to a fifth of the symbols. Put \(u=pa\). For a uniform binary generator matrix of dimension \(\lfloor u/64\rfloor\) the expected number of nonzero messages encoded to weight at most \(2u/5\) is at most

\[ 2^{u/64-u}\sum_{i\le2u/5}\binom ui
 \le 2^{u(1/64-1+H(2/5))}<1,\]

by the binomial theorem, with \(H\) binary entropy. Enumerate matrices in polynomial space until one works. For \(u<64\) repeat a single bit. Two codewords differ in more than two fifths of the symbols.

Take \(p=\min(m,\lfloor Q/2\rfloor)\) disjoint descending bands of \(2^a\) heights each, with \(a=\lfloor\log(Q/p)\rfloor\). In band \(i\) repeat the chosen symbol on a block of \(\lfloor m/p\rfloor\) fixed positions. Extend by zeros. A wrong majority costs at least \(m/(4p)\) replacements, so at most \(p/25\) blocks fail. This suffices for \(m\le\max\{q,100Q\}\), since \(Q=\Theta(q)\).

\textbf{Recovering from a wrong turn.} For larger \(m\) use the drop windows above, with \(p=Q-1\). Give each window \(l\) queries in each of \(t\) batches, where

\[ t=\min\{s,\lfloor m/(100p)\rfloor\},\qquad
 l=\lfloor m/(pt)\rfloor\ge100 .\]

A batch can distinguish many children of a search node, but each extra child costs us repetitions. Use branching factor

\[ L=\min\left\{\lfloor l/2\rfloor,\
        \max\{2,\lfloor m/(400\max(1,e))\rfloor\}\right\}.\]

Use \(2^a\) possible high-prefix lengths in each window, where

\[ a=\min\{\lfloor\log(1+\lfloor b/p\rfloor)\rfloor,\
          \lfloor\lceil t/4\rceil\log L\rfloor\}.\]

Put them in order in a complete \(L\)-ary tree of depth \(\lceil t/4\rceil\), padding unused leaves at the end. Extend every leaf by a path of length \(t\) carrying the same interval.

At a node test the two endpoints of its interval and all child boundaries in parallel. Each test asks whether the high prefix has at least a specified length. It costs one reading or is constant. Repeat each test \(\lfloor l/(L+1)\rfloor\) times and take majorities. If the prefix length lies outside the interval go to the parent. Otherwise descend to the indicated child. For inconsistent results take any adjacent step or stay put. Empty intervals always send us up. We use at most \(ptl\le m\) readings, ignoring any surplus.

Measure progress by the depth of the last common node with the true path minus the distance back to that node. A batch with correct comparisons gains one, even off the path. Any other batch loses at most one. A window therefore fails only if more than \(3t/8\) batches there have a wrong comparison. For more than a fifth of the windows to fail would take more than

\[ \frac{3pt}{80}\left\lfloor\frac{l}{L+1}\right\rfloor\]

replacements. This exceeds \(e\). Indeed \(ptl\ge0.99m\). For \(L=2\) the floor is at least \(0.32l\). For \(L\ge3\) it is at least \(l/(2(L+1))\), with \(L+1\le m/(300\max(1,e))\). Thus the code recovers \(\Omega(pa)\) bits.

If \(t<s\), then \(pt=\Theta(m)\) and the search term \(pt\log L\) is at least of order \(m\). Otherwise \(pt=\Theta(sq)\) and \(\log L=\Theta(\log(1+m/(sq+e)))\) by the two limits on branching. The window size supplies the other term in the minimum. This proves the stated order. It says nothing about computing a height efficiently.

\subsection{Encoding answers without solving for them}\label{encoding-answers-without-solving-for-them}

The sender above knows the message. We can also build the formula from a short input \(x\) when a fixed deterministic machine computes the message one bit at a time. For fixed queries use the first \(m\) positions. Choose \(k\) polynomially large in \(|x|\) so that the test for the symbol at \(t\) equaling \(j\) fits in \(2^{\lfloor r/8\rfloor}\) cells with input length at most \(r\). This includes indexed exponential-space answers on \((x,i)\) with \(i\) in binary, since the encoding itself uses polynomial space in \(k\) and the index has \(O(\log k)\) bits.

Open all \(Q\) candidates at every \(t\). Require the counting word followed by a fresh delimiter and an accepting history for that candidate. An automaton can guess a bad format, a bad count or a bad history using the earlier tests. Wrong candidates have no rejected word and cannot help anywhere in the window. For the right one the history length is at most \(2^{O(2^{\lfloor r/8\rfloor})}\) by counting configurations. Thus \(\log a_i=2^{e_j}+O(r)\) still holds and all record tests still use \(O(r)\) space. There are only \(bQ\) candidates. The reduction constructs the formula and the last linear proof in polynomial time without evaluating any message bit. This computational statement does not require that short inputs realize every possible message.

\section*{Contributions and review}
The author directed the research. OpenAI Codex developed the mathematical arguments and wrote the manuscript. AI systems reviewed the proofs and exposition. Independent human mathematical review is pending.

\raggedright{}
\bibliographystyle{alphaurl}
\bibliography{references}
\end{document}